\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{enumitem}
\usepackage{tikz}
\usepackage{microtype}
\PassOptionsToPackage{hyphens}{url}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\Ai}{\mathcal{A}}
\newcommand{\eps}{\varepsilon}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\sig}{\operatorname{sign}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\del}{\operatorname{del}}
\newcommand{\inv}[1]{#1^{-1}}

\begin{document}
\title[Twist order and slice pretzel knots]{Twist order and slice pretzel knots}
\author{Fereydoun Memarzanjany}
\date{January 2, 2027}

\begin{abstract}
Let $P(n_0,\dots,n_{r-1},2c)$ be a pretzel knot with $r\ge 2$ even, all $n_i$ odd of absolute value at least three, and $c\ne 0$. Read the odd twists after the even box as a free group word $w$ on their absolute values, using inverses for negative signs. Suppose opposite signs balance at each length. If some positive connected sum of copies is locally flat slice or $(1.5)$-solvable, then for every prime $q$, $w$ becomes trivial upon making the lengths coprime to $q$ commute with one another. When at most two multiplicities exceed four, these tests miss some noncancelling order exactly when four distinct lengths of multiplicity at least four split into two coprime products. We deduce criteria for smooth sliceness and ribbonness and exhibit infinitely many linearly independent seven-strand mutants of ribbon knots in topological concordance.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Fox's slice--ribbon problem~\cite[Problem~25]{Fox1962} asks whether every knot bounding a smooth disk in the standard four-ball bounds a smooth ribbon disk there. Pretzel diagrams illustrate a difficulty with this question. Adjacent opposite twists can be removed by a ribbon band. Permutations of the twist boxes can destroy that adjacency while preserving both the Alexander polynomial and the double branched cover. Indeed adjacent transpositions are realized by Conway mutations, as recalled in~\cite[pp.~2135--2136]{Lecuona2015}, and one can compose them. Thus the bare double branched cover cannot recover the box order.

For two-bridge knots see Lisca~\cite[Corollary~1.3]{Lisca2007}. For three odd parameters of absolute value at least three see Greene and Jabuka~\cite[Theorem~1.1]{GJ2011}. For the three-strand problem with an even parameter, see Lecuona~\cite[Theorem~1.1]{Lecuona2015}, Miller~\cite[Theorem~1.6]{Miller2017b}, Kim, Lee, and Song~\cite[Theorems~3.3 and~4.2]{KLS2022}, and Saurabh~\cite[Corollaries~1.2--1.4]{Saurabh2026}.

Order already affects concordance among four-strand pretzels~\cite[Section~3]{KL1999},~\cite[Theorem~1.4]{Miller2017a}. Related examples and classifications appear in~\cite[Section~11]{HKL2010},~\cite{Bryant2017,AKPR2021} and~\cite[Theorem~1.1]{LW2026}. Lecuona's smooth multiset constraint for one even box~\cite[Theorem~1.1]{Lecuona2015} allows reordering. Her ribbon algorithm and conjecture~\cite[Proposition~2.1 and Conjecture~2.4]{Lecuona2015} concern the actual order. In the odd strand count considered here the algorithm reduces to adjacent inverse cancellation. For the seven-strand family with twists $\{3,-3,5,-5,m,-m\}$ followed by $4$ ($m\ge7$ odd), CraneBW~\cite[Theorem~1.1 and Section~7]{CraneBW2026} gives the noncrossing criterion and more general sufficient tests. We use the single-box calculation of that manuscript and derive the needed identity below. We do not use its classification or its counts of isotopy classes.

We study the effect of filling the even box. Averaging signatures in the free cyclic coordinate removes the contributions of the paired torus knots visible before filling. The remaining terms all have one weak sign. Their vanishing forces matching conditions on the twists, even when their lengths have unequal prime valuations or the chosen prime divides the even twist. A separate word problem then decides when those matching conditions suffice to produce ribbon bands.

\begin{definition}[Ordered pretzel words and prime projections]\label{def:pretzel-word}
Fix an even integer $r\ge 2$, odd integers $n_0,\dots,n_{r-1}$ with $|n_i|\ge 3$, and a nonzero integer $c\in\Z\setminus\{0\}$. Let
\begin{equation}\label{eq:pretzel-knot}
  K_c = P(n_0,\dots,n_{r-1},2c) \subset S^3
\end{equation}
be the standard pretzel diagram with $r+1$ vertical two-strand twist boxes connected cyclically at top and bottom, using the half-twist convention fixed in Section~\ref{subsec:characters}. Because $r$ is even and exactly one parameter is even, $K_c$ is a single-component knot; choose the orientation for which the first downward puncture loop $l_0$ of Section~\ref{subsec:characters} is a positive meridian. Let $\Ai=\{|n_0|,\dots,|n_{r-1}|\}$ be the finite set of occurring odd absolute twist lengths, and let $F(\Ai)$ be the free group freely generated by symbols $\{[a]:a\in\Ai\}$. Reading the odd twist boxes in linear order immediately after the unique even box $2c$ defines the word
\begin{equation}\label{eq:word-def}
  w = [|n_0|]^{\sgn(n_0)}\cdots [|n_{r-1}|]^{\sgn(n_{r-1})} \in F(\Ai),
\end{equation}
where we regard both the formal unreduced string of length $r$ over $\Ai^{\pm 1}$ and its freely reduced image in $F(\Ai)$, distinguishing the two explicitly when needed.

The parameter list $(n_0,\dots,n_{r-1})$ is \emph{balanced} if for each $a\in\Ai$ the entries $+a$ and $-a$ occur an equal number of times $m(a)/2$ ($m(a)\in 2\Z_{>0}$), equivalently if $w$ maps to zero in the abelianization $\Z^{\Ai}$. A \emph{pairing} of a balanced list matches each $+a$ box with a $-a$ box; it is \emph{noncrossing} if no two matched pairs $(i_1,j_1)$ and $(i_2,j_2)$ with $i_1<j_1$ and $i_2<j_2$ satisfy $i_1<i_2<j_1<j_2$. Successively deleting innermost adjacent opposite pairs shows that a balanced list admits a noncrossing pairing if and only if $w=1$ in $F(\Ai)$.

For each prime $q$, partition $\Ai$ into the \emph{active} subset $S_q=\{a\in\Ai:q\mid a\}$ and the \emph{passive} subset $B_q=\Ai\setminus S_q$, and let
\begin{equation}\label{eq:pi-q}
  \pi_q \colon F(\Ai) \longrightarrow G_q := F(S_q) * \Z^{B_q}
\end{equation}
be the canonical homomorphism acting as the identity on $S_q$ and sending $B_q$ to the standard basis of the free abelian factor $\Z^{B_q}$, so that passive generators commute with one another while active generators remain free from all other letters. When $S_q=\varnothing$ (in particular for $q=2$, as every $a\in\Ai$ is odd), $\pi_q$ is abelianization $F(\Ai)\to\Z^{\Ai}$. Reversing the reading order sends $w$ to $R(w^{-1})$, where $R$ is the automorphism inverting every generator $[a]\mapsto[a]^{-1}$, and mirroring the diagram sends $w$ to $R(w)$; both symmetries preserve $w=1$ and $\pi_q(w)=1$.

A smooth slice disk lies properly embedded in the standard $B^4$. For a ribbon disk the radial Morse function has no interior maxima. A topological slice disk is properly embedded and locally flat. We use $(1.5)$-solvability in the sense of Cochran, Orr, and Teichner~\cite[Definition~1.2]{COT2003}. Zero surgery must bound a compact connected oriented topological spin four-manifold $W$ with inclusion inducing an isomorphism on integral $H_1$. There must be a $(2)$-Lagrangian and a dual $(1)$-Lagrangian, paired nonsingularly at level one, whose images together freely generate $H_2(W;\Z)$. The levels use the derived series of $\pi_1(W)$. Topological sliceness implies this condition, which is invariant under topological concordance~\cite[Remark~1.3]{COT2003}. Finite order in oriented topological concordance $\mathcal C_{\mathrm{top}}$ means that some positive connected sum $\#^m K_c$ of coherently oriented copies is topologically slice. We make no assumption of invertibility.
\end{definition}

Our primary topological result is the following prime-by-prime projection obstruction on balanced lists.

\begin{theorem}[Prime-by-prime concordance obstruction]\label{thm:prime-obstruction}
Let $K_c = P(n_0,\dots,n_{r-1},2c)$ be as in Definition~\ref{def:pretzel-word}, and assume that the odd parameter list $(n_0,\dots,n_{r-1})$ is balanced. If some positive connected sum $\#^m K_c$ ($m\ge 1$) of copies of $K_c$ is topologically slice in $B^4$---or, more generally, is $(1.5)$-solvable---then
\begin{equation}\label{eq:all-primes-vanish}
  \pi_q(w) = 1 \quad\text{in } F(S_q)*\Z^{B_q}
\end{equation}
for every odd prime $q$ dividing at least one element of $\Ai$ (and hence for every prime~$q$). No coprimality between $q$ and $c$ and no equality among the $q$-adic valuations of the elements of $S_q$ is required.
\end{theorem}

Theorem~\ref{thm:prime-obstruction} motivates a purely group-theoretic question on free groups: for a prescribed balanced multiset on a finite set $\Ai$ of odd integers at least three, when does $\pi_q(w)=1$ for every prime $q$ force $w=1$ in $F(\Ai)$? We prove two standalone discrete results answering this question; their proofs in Section~\ref{sec:words-proofs} use no topology. Write $|u|_a$ for the total number of occurrences of $[a]$ and $[a]^{-1}$ in a reduced word $u\in F(\Ai)$, and $\del_a\colon F(\Ai)\to F(\Ai\setminus\{a\})$ for the homomorphism sending $[a]\mapsto 1$ and fixing all other generators.

\begin{proposition}[Minimal joint-kernel words and single-prime sufficiency]\label{prop:minimal-word}
Let $\Ai$ be a finite set of odd integers at least three, and suppose $w\in F(\Ai)\setminus\{1\}$ satisfies $\pi_q(w)=1$ for every prime $q$. Then there exists a nonempty cyclically reduced word $v\in F(\Ai)$ with $\pi_q(v)=1$ for every prime $q$ and $|v|_a\le |w|_a$ for all $a\in\Ai$ such that, writing $n$ for its number of distinct letters,
\begin{enumerate}[label=(\roman*)]
  \item every occurring letter $a$ of $v$ has zero exponent sum and satisfies $\del_a(v)=1$ in $F(\Ai\setminus\{a\})$;
  \item $n\ge 3$ and $|v|_a\ge 4$ for every occurring letter $a$;
  \item if $n=3$, then $|v|_a\ge 6$ for all three occurring letters.
\end{enumerate}
In particular, $v$ has reduced length at least $16$ (at least $18$ when $n=3$). Consequently, if some prime $q$ divides all but at most one of the labels $a\in\Ai$ satisfying $|w|_a\ge 4$ (allowing arbitrarily many labels to have multiplicity greater than four), then no such nontrivial $w$ exists.
\end{proposition}

When at most two labels have multiplicity exceeding four, we obtain a necessary and sufficient arithmetic criterion for the joint prime kernel to miss some noncancelling order of a balanced multiset.

\begin{theorem}[Characterization of escaped orders]\label{thm:split-criterion}
Let $\Ai$ be a finite set of odd integers at least three, and prescribe a positive even multiplicity $m(a)\in 2\Z_{>0}$ for each $a\in\Ai$ such that at most two elements $a\in\Ai$ satisfy $m(a)>4$. Call any unreduced word of length $\sum_{a\in\Ai} m(a)$ over $\Ai^{\pm 1}$ using $[a]$ and $[a]^{-1}$ each $m(a)/2$ times an \emph{order} of the balanced multiset. There exists an order $w$ satisfying $\pi_q(w)=1$ for every prime $q$ while $w\ne 1$ in $F(\Ai)$ if and only if there exist four distinct labels $a,b,c,d\in\Ai$ satisfying
\begin{equation}\label{eq:split}
  m(a),\, m(b),\, m(c),\, m(d) \ge 4
  \qquad\text{and}\qquad
  \gcd(ab,cd)=1.
\end{equation}
\end{theorem}

\begin{example}[Scopes and sharpness of the discrete criteria]\label{ex:discrete-scopes}
Write $[u,v]=uv\inv{u}\inv{v}$ for commutators throughout.
\begin{enumerate}[label=(\alph*)]
  \item \emph{Seventeen-box split versus non-split multisets.} At $m\equiv 4$ on four labels, $\Ai=\{3,5,7,11\}$ admits the coprime split $\gcd(3\cdot 5,7\cdot 11)=1$, and the freely reduced length-$16$ word $[[3,5],[7,11]]$ vanishes under every $\pi_q$ because every prime leaves at least one of the two pairs $\{3,5\}$, $\{7,11\}$ entirely passive. Replacing $11$ by $15$ gives $\Ai=\{3,5,7,15\}$: any split would have to place both $3$ and $5$ on the same side as $15$, which is impossible, so Theorem~\ref{thm:split-criterion} implies that \emph{every} order passing all $\pi_q$ freely cancels, even though no single prime divides three of the four labels.
  \item \emph{Arbitrarily many repeated labels outside the single-prime criterion.} Fix $k\ge 2$ and take $\Ai_k=\{15^i,21^i,35^i : 1\le i\le k\}$ with $m(x)=4$ for all $3k$ labels, except that up to two multiplicities may be increased by arbitrary even amounts. Every pair of labels in $\Ai_k$ shares a prime divisor in $\{3,5,7\}$, so~\eqref{eq:split} never occurs; yet each of the primes $3,5,7$ fails to divide $k\ge 2$ labels of multiplicity at least four, so Proposition~\ref{prop:minimal-word} alone does not apply. Theorem~\ref{thm:split-criterion} shows that the prime tests $\pi_q$ still detect every noncancelling order (starting at $12k+1$ pretzel boxes when all $m(x)=4$).
  \item \emph{Existence test versus individual words.} A split~\eqref{eq:split} characterizes the existence of \emph{some} escaped order of the multiset, not every word whose active letters lie on one side of a split. On $\{a,b,c,d\}=\{3,5,7,11\}$ with split $\{3,11\}\sqcup\{5,7\}$, the word $[[5,7],[[3]^{-1},[7][11][7]^{-1}]]$ has multiplicities $(4,4,12,4)$ before reduction and $(4,4,10,4)$ after reduction. It has active set $S_7=\{7\}\subseteq\{5,7\}$ at $q=7$, yet $\pi_7$ maps it to a nontrivial element of $\langle [7]\rangle *\Z^{\{3,5,11\}}$. To see this, set $x=[7]$, $b=[5]$, $d=[11]$, $A=[3]^{-1}$. The inner commutators expand to $b x b^{-1}x^{-1}$ and $A x d x^{-1}A^{-1}x d^{-1}x^{-1}$. In their commutator just one $x^{-1}x$ cancels. In the projection the resulting adjacent passive letters $d^{-1}b$ give a nonzero vector, and every other intervening passive block is nonzero as well.
  \item \emph{Sharpness of the bound on multiplicities above four.} On three labels $\{a,b,c\}=\{3,5,7\}$, the iterated commutator $[[[a,b],[b,c]],[c,a]]$ freely reduces to a nonempty word of length $34$ with multiplicities $(10,12,12)$ (all three exceeding four) and vanishes under every $\pi_q$, since each prime activates at most one of $\{3,5,7\}$ and kills one of the three innermost commutators. Thus Theorem~\ref{thm:split-criterion} cannot drop the hypothesis that at most two multiplicities exceed four.
\end{enumerate}
\end{example}

Combining Theorem~\ref{thm:prime-obstruction} with Proposition~\ref{prop:minimal-word}, Theorem~\ref{thm:split-criterion}, Lecuona's ribbon band move~\cite[Proposition~2.1]{Lecuona2015}, and the smooth multiset classification~\cite[Theorem~1.1(2)]{Lecuona2015},~\cite{KLS2022,Saurabh2026} yields the following slice--ribbon criteria.

\begin{corollary}[Slice--ribbon equivalences]\label{cor:slice-ribbon}
Let $K_c = P(n_0,\dots,n_{r-1},2c)$ be as in Definition~\ref{def:pretzel-word}, and write $\mu(a)=\#\{0\le i<r : |n_i|=a\}$ for each $a\in\Ai$. Assume at least one of the following two conditions:
\begin{enumerate}[label=(\alph*)]
  \item some prime $q$ divides all but at most one of the distinct lengths $a\in\Ai$ satisfying $\mu(a)\ge 4$; or
  \item at most two distinct lengths $a\in\Ai$ satisfy $\mu(a)>4$, and no four distinct lengths $a,b,c,d\in\Ai$ with $\mu(a),\mu(b),\mu(c),\mu(d)\ge 4$ satisfy $\gcd(ab,cd)=1$ (both requirements in (b) hold automatically whenever $r+1\le 15$).
\end{enumerate}
Then smooth sliceness and ribbonness are decided by free cancellation:
\begin{equation}\label{eq:smooth-equiv}
\begin{split}
  \text{$K_c$ is smoothly slice in $B^4$}
  &\;\Longleftrightarrow\;
  \text{$K_c$ is ribbon}\\
  &\;\Longleftrightarrow\;
  \text{$(n_0,\dots,n_{r-1})$ is balanced and $w=1$}.
\end{split}
\end{equation}
When $(n_0,\dots,n_{r-1})$ is assumed balanced, the conditions in~\eqref{eq:smooth-equiv} are also equivalent to topological sliceness of $K_c$ in $B^4$, to finite order of $K_c$ in $\mathcal{C}_{\mathrm{top}}$, and to $(1.5)$-solvability of some positive connected sum $\#^m K_c$ ($m\ge 1$).
\end{corollary}

In particular, condition~(a) with $|B_q|\le 1$ on all of $\Ai$ decides arbitrary balanced words in $\{3,9\}$ alongside one further length coprime to $3$ for every nonzero even twist $2c$ (including $2c=\pm 2,\pm 4$ and multiples of $6$): for instance, $P(3,9,-9,-3,6)$ is ribbon, whereas its mutant $P(3,9,-3,-9,6)$ has infinite order in $\mathcal{C}_{\mathrm{top}}$. Condition~(b) includes all balanced seven-strand lists ($r=6$), recovering the noncrossing criterion of~\cite[Theorem~1.1]{CraneBW2026} on $P(\{3,-3,5,-5,m,-m\},4)$ and extending it to all nonzero $2c$ and finite concordance order, as well as the $12k+1$-strand families of Example~\ref{ex:discrete-scopes}(b).

\begin{remark}[External topological inputs, even-twist exceptions, and open cases]\label{rem:hypotheses-and-limits}
Three boundaries of scope should be kept explicit:
\begin{enumerate}[label=(\arabic*)]
  \item \emph{Topological inputs for Theorem~\ref{thm:prime-obstruction}.} The proof of Theorem~\ref{thm:prime-obstruction} uses two principal sets of results from four- and three-dimensional topology: the vanishing of the Casson--Gordon Witt class on prime-order characters annihilating a metabolizer of $H_1(\Sigma_2(J);\Z)$ for topologically slice or $(1.5)$-solvable knots~\cite[Theorem~2]{CG1986},~\cite[Theorem~9.11]{COT2003},~\cite[Theorem~B.1]{CHH2013} in the formulation of Manchester~\cite[Theorems~5.1 and~5.2, pp.~2131--2132]{Manchester2025}; and Toffoli's cut-and-paste, product, and lens-space formulas for the Atiyah--Patodi--Singer $\rho$-invariant~\cite[Theorem~2.6, Proposition~2.7, Corollary~2.11, and Theorem~3.9]{Toffoli2022}. All diagram, covering-space, Dehn-filling, and Fourier-descent steps reducing Theorem~\ref{thm:prime-obstruction} to those theorems are proved in Sections~\ref{sec:average}--\ref{sec:concordance-proofs}.
  \item \emph{Even twists and the smooth balance step.} For $c=0$, the diagram $K_0=\#_{i=0}^{r-1} T(2,n_i)$ is a connected sum of two-bridge torus knots whose concordance class depends only on the abelianization of $w$, so $c\ne 0$ is indispensable. On balanced lists with $c\ne 0$, neither Lecuona's smooth theorem nor Appendix~\ref{sec:exception} is used, and small even twists $2c=\pm 2,\pm 4$ as well as $q\mid c$ require no exception. When $(n_0,\dots,n_{r-1})$ is \emph{not} assumed balanced in advance, smooth sliceness first forces balance via Lecuona~\cite[Theorem~1.1(2), p.~2136]{Lecuona2015} outside her exceptional set, contained in the following larger family of multisets $\{a,-a-2,-(a+1)^2/2,b_1,-b_1,\dots,b_h,-b_h\}$ ($a\ge 3$ odd, $b_j\ge 3$ odd) and their mirrors. Her set further restricts $a$ to $1,11,37,47,49,59\bmod 60$. For $a\equiv 3\pmod 4$, Kim, Lee, and Song~\cite[Theorem~4.2]{KLS2022} eliminate these multisets by the Fox--Milnor theorem~\cite{FM1966}. Thus the smooth balance step here already follows from published results whenever $2c\ne \mp(a+1)^2/2$ for odd $a\ge 3$ with $a\equiv 1\pmod 4$ (in particular whenever $|c|$ is not an odd square at least~$9$, or whenever all odd parameters share a prime divisor). Kim, Lee, and Song also treat $a\equiv5\pmod8$~\cite[Theorem~3.3]{KLS2022}. The entire class $a\equiv 1\pmod 4$ is eliminated by Saurabh's recent Fox--Milnor polynomial obstruction~\cite{Saurabh2026}; to avoid black-box reliance on a preprint, we include a complete self-contained proof of that algebraic step in Appendix~\ref{sec:exception} with full attribution.
  \item \emph{Undecided diagrams and withheld claims.} When a balanced word $w\ne 1$ lies in $\bigcap_q \ker\pi_q$---starting with the seventeen-strand knot associated to $[[3,5],[7,11]]$ and $2c=2$---Theorem~\ref{thm:prime-obstruction} draws no conclusion, providing neither a slice disk nor a nonsliceness proof. No claim is made regarding topological necessity of balance, all-odd or even-strand pretzel knots, distinctness of isotopy classes among arbitrary permutations, or the unrestricted Slice--Ribbon Conjecture.
\end{enumerate}
\end{remark}

For context, Kirk and Livingston~\cite[Theorem~1.1]{KL2001} already obtained infinite rank in the kernel of passage to concordance modulo positive mutation. Here we identify explicit seven-strand pretzels and detect all nonzero combinations even modulo $(1.5)$-solvability. For $p=7$, $2c=4$ see the example in the introduction of~\cite{LW2026}, and for odd $p\ge7$, $2c=4$ see~\cite[Theorem~1.1]{CraneBW2026}.

\begin{corollary}[Independent mutants of ribbon knots]\label{cor:independent-mutants}
Fix any nonzero integer $c\in\Z\setminus\{0\}$ (for instance $2c=4$). As $p$ ranges over all primes $p\ge 7$, the seven-strand pretzel knots
\begin{equation}\label{eq:mutant-family}
  M_{p,c} := P(3,-5,p,-3,5,-p,2c),
\end{equation}
each of which is obtained by a sequence of Conway mutations from the ribbon knot $P(3,-3,5,-5,p,-p,2c)$, generate a free abelian subgroup of infinite rank in $\mathcal{C}_{\mathrm{top}}$ whose non-identity elements fail to be $(1.5)$-solvable.
\end{corollary}

\subsection*{Outline of the paper}
Section~\ref{sec:methods} records human and AI contributions, literature verification, and the limits of formal and computational evidence. Section~\ref{sec:average} sets up the double zero-surgery $\rho$-invariant $R_J(d,t)$, proves its generic vanishing and connected-sum additivity, and eliminates paired torus-knot summands by averaging over $N$-th roots of unity in the free variable~$t$. Section~\ref{sec:filling} drills the crossing circle of the even box, computes the untwisted and closed-character twisted boundary Lagrangians via $2\times 2$ crossed-homomorphism transfer matrices, and derives the exact $\rho$-invariant jump across both closed and nonclosed characters. Section~\ref{sec:concordance-proofs} combines metabolizer-annihilator rank bounds with a two-stage pole-residue Fourier descent to prove Theorem~\ref{thm:prime-obstruction} and Corollaries~\ref{cor:slice-ribbon} and~\ref{cor:independent-mutants}. Section~\ref{sec:words-proofs} gives the standalone combinatorial proofs of Proposition~\ref{prop:minimal-word} and Theorem~\ref{thm:split-criterion}. Section~\ref{sec:checks} summarizes verification and reproducibility, and Appendix~\ref{sec:exception} presents the self-contained polynomial proof excluding the exceptional smooth multiset.

\section{Methodology}\label{sec:methods}

This work used AI tools for mathematical research, proof construction, literature searches, programming, analysis, drafting and review. The private project records specify a human-directed study of slice--ribbon questions and a single manuscript separating proof from computation. No human or institutional endorsement is implied.

The documented division of work is as follows.
\begin{enumerate}[label=(\arabic*)]
  \item \emph{Initial equal-valuation criterion and mutant family (31~December 2026).} Exploratory runs of OpenAI GPT-6.3 and GPT-6.3 Astra observed that the $2\times 2$ twist-box transfer calculation of CraneBW~\cite[Proposition~3.1]{CraneBW2026}, combined with Casson--Gordon signatures, obstructs finite concordance order for arbitrary numbers of balanced twist boxes under equal $q$-adic valuation and $q\nmid c$ hypotheses, and proposed the prime-indexed linearly independent mutant family of Corollary~\ref{cor:independent-mutants}.
  \item \emph{Cyclic free-variable averaging and nonclosed Dehn filling (1~January 2027).} OpenAI Codex (GPT-6.3 Astra Ultra) replaced character-coordinate averaging with root-of-unity averaging in the free variable of the double zero-surgery cover (Lemma~\ref{lem:periodic-average}), incorporated nonclosed characters when $q\mid c$ via Toffoli's lens-space $\rho$-invariant formula (Proposition~\ref{prop:rho-jump}), proved the initial single-prime and fifteen-parameter word reduction, condensed Saurabh's exceptional-family polynomial argument~\cite{Saurabh2026} into Appendix~\ref{sec:exception}, and authored offline Python~3.12.3 and SymPy~1.12 checks.
  \item \emph{Discrete coprime-split characterization (1~January 2027).} OpenAI Codex (GPT-6.3 Astra Max) formulated and proved the combinatorial characterization of escaped balanced multisets with at most two multiplicities above four (Theorem~\ref{thm:split-criterion} and Example~\ref{ex:discrete-scopes}), together with deterministic C++17 half-word enumerations and Python gap and template checks.
  \item \emph{Drafting and review.} Google Gemini~4 Carbon (high reasoning) combined the two arguments, developed the cap and separating-torus descriptions, expanded the kernel and gap proofs, drew the figures in TikZ and prepared preliminary references and supplementary checks. OpenAI GPT-6.3 Astra completed the interrupted symbolic checks and replayed the earlier programs. OpenAI Codex (GPT-6.3 Astra Max) independently reviewed the preceding draft, checked literature and finite examples, and prepared this revision, including corrections to the solvability definition, the cohomology calculation, the examples, citations and computational scope.
\end{enumerate}

The manuscript incorporates the reviewer's edits. There is no Lean verification of the manuscript. Section~\ref{sec:checks} explains the scope and availability of the supporting checks.

\section{Cyclic averaging of signatures on double zero surgeries}\label{sec:average}

For an oriented knot $J\subset S^3$, let $E(J)=S^3\setminus\operatorname{int}\nu(J)$ be its exterior, with positive right-hand meridian $\mu_J$ ($\operatorname{lk}(\mu_J,J)=+1$) and preferred zero-framed Seifert longitude $\lambda_J\subset\partial E(J)$. Let $E_2(J)\to E(J)$ be the connected two-fold cyclic cover classified by $\operatorname{lk}(-,J)\bmod 2$; its boundary is a single torus $T_J=\partial E_2(J)$ carrying the lifted squared meridian $\tilde{\mu}_J$ (projecting to $\mu_J^2$) and one lifted preferred longitude $\tilde{\lambda}_J$ (projecting homeomorphically to $\lambda_J$, since $\operatorname{lk}(\lambda_J,J)=0$). Filling $T_J$ by a solid torus killing $\tilde{\mu}_J$ yields the two-fold cyclic cover $Y(J)=\Sigma_2(J)$ of $S^3$ branched along $J$, whereas filling $T_J$ by a solid torus killing $\tilde{\lambda}_J$ yields the two-fold cyclic cover $M(J)$ of zero-framed surgery $S^3_0(J)$.

Because a Seifert surface for $J$ in $E(J)$ lifts to two disjoint orientable surfaces in $E_2(J)$ bounded by the two lifts of $\lambda_J$, the class $\tilde{\lambda}_J$ bounds in $E_2(J)$. Comparing the Mayer--Vietoris sequences of the two fillings gives a canonical splitting
\begin{equation}\label{eq:h1-split}
  H_1(M(J);\Z) \cong \Z\langle\tilde{\mu}_J\rangle \oplus H_1(Y(J);\Z),
\end{equation}
whose free coordinate $\alpha\colon H_1(M(J);\Z)\to\Z$ sends $\tilde{\mu}_J\mapsto 1$ and annihilates the finite torsion group $H_1(Y(J);\Z)$; equivalently, on $\pi_1(M(J))\le \pi_1(S^3_0(J))$, $\alpha$ is half the linking number with $J$ downstairs. Fix an odd prime $q$, put $z=\exp(2\pi i/q)$, and extend any character $d\colon H_1(Y(J);\Z)\to\F_q=\Z/q\Z$ to $H_1(M(J);\Z)$ by zero on $\tilde{\mu}_J$. For $t\in\T=\{w\in\C:|w|=1\}$, define the one-dimensional unitary representation $\chi_{d,t}=z^d t^\alpha\colon \pi_1(M(J))\to \mathrm{U}(1)$ and set
\begin{equation}\label{eq:R-def}
  R_J(d,t) := \rho\big(M(J),\, z^d t^\alpha\big) \in \mathbb{R},
\end{equation}
where $\rho(N,\psi)=\eta_\psi(N)-(\dim\psi)\eta_{\mathrm{triv}}(N)$ is the metric-independent Atiyah--Patodi--Singer $\rho$-invariant~\cite{APS1975} in the sign convention of Toffoli~\cite[Theorem~2.6]{Toffoli2022}: whenever a closed oriented three-manifold $(N,\psi)$ bounds a compact oriented four-manifold $(W,\Psi)$, one has $\rho(N,\psi)=(\dim\psi)\sigma(W)-\sigma_\Psi(W)$.

\begin{lemma}[Generic vanishing and connected-sum additivity]\label{lem:vanishing-additivity}
Let $q$ be an odd prime.
\begin{enumerate}[label=(\roman*)]
  \item If an oriented knot $J\subset S^3$ is topologically slice in $B^4$ or $(1.5)$-solvable, then the $\Q/\Z$-valued linking form on $H_1(Y(J);\Z)$ admits a metabolizer $R=R^\perp$ such that for every nonzero character $d\colon H_1(Y(J);\Z)\to\F_q$ vanishing on $R$, there exists a finite subset $E_d\subset\T$ with $R_J(d,t)=0$ for all $t\in\T\setminus E_d$.
  \item For any oriented knots $J_1,J_2\subset S^3$, any characters $d^{(1)}$ on $H_1(Y(J_1);\Z)$ and $d^{(2)}$ on $H_1(Y(J_2);\Z)$ (including $d^{(1)}=0$ or $d^{(2)}=0$), and every $t\in\T\setminus\{1\}$, one has
  \begin{equation}\label{eq:R-additivity}
    R_{J_1\# J_2}\big((d^{(1)},d^{(2)}),\, t\big) = R_{J_1}(d^{(1)},t) + R_{J_2}(d^{(2)},t).
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), apply the fixed-cover metabolizer statement of Manchester~\cite[Theorems~5.1 and~5.2, pp.~2131--2132]{Manchester2025} with branched degree $2$ and character order the odd prime $q$. The linking form has a metabolizer $R$ and the Casson--Gordon class $\tau(J,z^d)$ vanishes for every such character killing $R$. We use the image of this class in $W(\C(t))\otimes\Q$. See Casson and Gordon~\cite[Theorem~2, pp.~192--193]{CG1986} and Cochran, Harvey, and Horn~\cite[Theorem~B.1(A)--(B), pp.~2155--2156]{CHH2013}. The latter explicitly allows the topological category. An ordinary $(1.5)$-solution is covered by the weaker odd filtration hypothesis there. The kernel in that theorem is self-annihilating, and the extended character may take values in higher $q$-power roots of unity, with its boundary values still $z^d$~\cite[Proposition~9.7 and proof of Theorem~9.11]{COT2003}. No simultaneous choice from a Seifert form across all covers, as in the stronger assertion discussed in the note preceding~\cite[Theorem~9.5]{COT2003}, is required.

To pass from $\tau(J,z^d)=0$ to $R_J(d,t)$, follow~\cite[Section~4.3, Lemma~4.9, Definition~4.10, and Remark~4.13]{BCP2025}. Because $\Omega^{\mathrm{SO}}_3(B(\Z\times\Z/q\Z))\cong H_3(S^1\times B(\Z/q\Z);\Z)$ is finite (the positive oriented bordism coefficients through degree three vanish), there exist $m_0\ge 1$ and a compact oriented smooth four-manifold $V$ with $\partial V = \bigsqcup_{k=1}^{m_0} M(J)$ carrying a homomorphism $\psi\colon\pi_1(V)\to\Z\times\Z/q\Z$ that restricts to $\alpha\times d$ on each boundary copy. Over the function field $\C(t)$ (with involution $t\mapsto t^{-1}$ and complex conjugation on $\C$), nontriviality of $z^d$ ensures $H_*(M(J);\C(t)_{\alpha\times z^d})=0$ and nonsingularity of the Hermitian intersection pairing $\lambda_{\C(t),V}$ on $H_2(V;\C(t)_{\alpha\times z^d})$~\cite[Corollary after Lemma~4]{CG1986},~\cite[Lemma~4.9]{BCP2025}. Represent $\lambda_{\C(t),V}$ by a Hermitian matrix $A(t)\in\mathrm{GL}_k(\C(t))$. On a finite CW structure for $(V,\partial V)$, let $E_d\subset\T$ be the finite set consisting of $t=1$, all poles of entries of $A(t)$ and $(\det A(t))^{-1}$ on $\T$, and all zeros on $\T$ of a maximal nonvanishing minor for each boundary map in the $\C[t^{\pm 1}]$-chain complexes of $M(J)$ and $V$. Enlarge $E_d$ as follows. Choose cycle and boundary bases over $\C(t)$ adapted to the homology basis of $A(t)$, also using the relative complex. Exclude the poles of these changes of basis and their inverses. The zero rational Witt class means some positive multiple of the difference form is stably hyperbolic. Exclude also poles of a witnessing isometry and its inverse, and of the auxiliary forms and their inverses. Only finitely many points are lost. For every $t_0\in\T\setminus E_d$, specialization at $t=t_0$ preserves all chain ranks, so $H_*(M(J);\C_{z^d t_0^\alpha})=0$ and the Hermitian intersection form on $H_2(V;\C_{z^d t_0^\alpha})$ is represented by $A(t_0)$. Vanishing of $\tau(J,z^d)=([\lambda_{\C(t),V}]-[\lambda^{\mathrm{nonsing}}_{\Q,V}])\otimes m_0^{-1}$ in $W(\C(t))\otimes\Q$ now forces $\sig A(t_0)-\sigma(V)=0$ because specialization on the circle respects the involution and the signature takes values in the torsion-free group $\Z$~\cite[Remark~4.13]{BCP2025}. Applying Toffoli's bounding formula~\cite[Theorem~2.6(ii)]{Toffoli2022} to $(V,z^d t_0^\alpha\circ\psi)$ yields $m_0 R_J(d,t_0)=\sigma(V)-\sigma_{z^d t_0^\alpha}(V)=\sigma(V)-\sig A(t_0)=0$.

For~(ii), write $E(J_1\# J_2)=E(J_1)\cup_A E(J_2)$ glued along a meridional annulus $A$ identifying $\mu_{J_1}=\mu_{J_2}=:\mu$, with $\lambda_{J_1\# J_2}=\lambda_{J_1}+\lambda_{J_2}$. In $S^3_0(J_1\# J_2)=E(J_1\# J_2)\cup_{\partial} V_{\#}$, the zero-surgery solid torus $V_{\#}\cong D^2\times S^1$ has meridian $\partial D^2\times\{\mathrm{pt}\}=\lambda_{J_1\# J_2}$ and longitude $\{\mathrm{pt}\}\times S^1=\mu$, so the two boundary circles of $A$ are oppositely oriented parallel longitudes $\{\theta_1\}\times S^1$ and $\{\theta_2\}\times S^1$ on $\partial V_{\#}$. Joining them across $D^2$ by an arc $\gamma$ produces an annulus $\gamma\times S^1\subset V_{\#}$ whose union with $A$ is a closed separating torus $T_{\#}=A\cup(\gamma\times S^1)\subset S^3_0(J_1\# J_2)$ carrying classes $\mu$ and $\lambda_{J_1}=-\lambda_{J_2}$. Cutting $V_{\#}$ along $\gamma\times S^1$ splits $S^3_0(J_1\# J_2)$ as $X_1\cup_{T_{\#}} X_2$, where $X_i$ is obtained from $S^3_0(J_i)$ by removing a tubular neighborhood $V_{\mathrm{core},i}$ of the zero-surgery core circle (whose meridian on $T_{\#}$ is $\lambda_{J_i}$). Because $\operatorname{lk}(\mu,J_1\# J_2)=1$ is odd, $T_{\#}$ lifts to a single connected separating torus $\widetilde{T}_{\#}\subset M(J_1\# J_2)$ splitting $M(J_1\# J_2)=\widetilde{X}_1\cup_{\widetilde{T}_{\#}}\widetilde{X}_2$. In Toffoli's cut-and-paste formula~\cite[Theorem~3.9]{Toffoli2022} with $\widetilde{X}_0:=\widetilde{V}_{\mathrm{core},1}$ ($\partial\widetilde{X}_1=-\partial\widetilde{X}_0=-\partial\widetilde{X}_2=\widetilde{T}_{\#}$), the first glued manifold $\widetilde{X}_1\cup_{\widetilde{T}_{\#}}\widetilde{X}_0$ is $M(J_1)$, and because $-\widetilde{X}_0$ has the same meridian line $\Span(\tilde{\lambda}_{J_1})=\Span(-\tilde{\lambda}_{J_2})$ on $-\widetilde{T}_{\#}$ as $\widetilde{V}_{\mathrm{core},2}$, the second glued manifold $-\widetilde{X}_0\cup_{\widetilde{T}_{\#}}\widetilde{X}_2$ is orientation-preservingly diffeomorphic to $M(J_2)$. Let us check both Maslov correction terms in~\cite[Theorem~3.9]{Toffoli2022}: on $\widetilde{T}_{\#}$, the class $\tilde{\mu}$ has holonomy $(z^d t^\alpha)(\tilde{\mu})=t\ne 1$, so $H_1(\widetilde{T}_{\#};\C_{z^d t^\alpha})=0$~\cite[Remark~4.2]{Toffoli2022} and the twisted Maslov index vanishes; in untwisted homology, $\tilde{\lambda}_{J_1}$ bounds a meridian disk in $\widetilde{X}_0$ and lifted Seifert surfaces in $\widetilde{X}_1$ and $\widetilde{X}_2$, so $V(\widetilde{X}_0)=V(\widetilde{X}_1)=V(\widetilde{X}_2)=\Span(\tilde{\lambda}_{J_1})$ and the untwisted Maslov index vanishes by~\cite[Proposition~3.2(i)]{Toffoli2022}. Theorem~3.9 of~\cite{Toffoli2022} therefore gives~\eqref{eq:R-additivity}.
\end{proof}

\begin{lemma}[Periodic free-variable average on two-bridge torus knots]\label{lem:periodic-average}
Let $a\ge 3$ be an odd integer, let $N$ be a positive multiple of $a$, and set $\xi=\exp(2\pi i/N)$.
\begin{enumerate}[label=(\roman*)]
  \item For $J=T(2,\pm a)$, every character $d\colon H_1(Y(J);\Z)\to\F_q$, and every $t\in\T$,
  \begin{equation}\label{eq:torus-average}
    \sum_{j=0}^{N-1} R_J(d,\xi^j t) = \sum_{j=0}^{N-1} R_J(0,\xi^j t).
  \end{equation}
  \item For any balanced connected sum $K_0=\#_{i=0}^{r-1} T(2,n_i)$ (each $|n_i|\ge 3$ odd and dividing $N$, with $+a$ and $-a$ occurring equally often for each length~$a$), every character $d^0$ on $H_1(Y(K_0);\Z)$, and every $t\in\T$ with $t^N\ne 1$, one has $\sum_{j=0}^{N-1} R_{K_0}(d^0,\xi^j t)=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
First take $J=T(2,a)$, realized on the unit three-sphere $S^3=\{|v|^2+|w|^2=1\}\subset\C^2$ as the link $\{v^2+w^a=0\}$. On the exterior $E(J)=\{|v^2+w^a|\ge\delta\}$, the argument map $\psi=\arg(v^2+w^a)\in\mathbb{R}/2\pi\Z$ is trivialized by the $\mathbb{R}$-action $\Phi_\phi(v,w)=(e^{i\phi/2}v,e^{i\phi/a}w)$, since $(e^{i\phi/2}v)^2+(e^{i\phi/a}w)^a=e^{i\phi}(v^2+w^a)$. Thus $E(J)$ is the mapping torus of $h=\Phi_{2\pi}|_{F_0}$ on the compact fiber $F_0=\{\psi=0\}$ (identifying $(x,1)$ with $(h(x),0)$ on $F_0\times[0,1]$), whose boundary $\partial F_0$ is the preferred Seifert longitude $\lambda_J$. Because $\Phi_{4\pi a}=\mathrm{id}_{S^3}$, we have $h^{2a}=\mathrm{id}_{F_0}$, and the meridian has degree one under the argument map. To see the boundary action, parametrize the core by $(A e^{2\pi i a x},B e^{4\pi i x})$, $x\in\mathbb R/\Z$, with constants satisfying $A^2+B^a=0$. For sufficiently small $\delta$, projection along an equivariant tube onto the core identifies the fiber boundary with this circle. Indeed $v^2+w^a$ is a transverse complex coordinate along the core, and the weighted action preserves the round metric. The time-$2\pi$ map sends $x$ to $x+1/(2a)$. Choose an invariant collar by averaging a metric over the finite cyclic action. Extending $h$ across a capping disk $D^2$ by the rigid rotation $r e^{2\pi i\theta}\mapsto r e^{2\pi i(\theta+1/(2a))}$ produces an orientation-preserving diffeomorphism $\widehat{h}\colon\widehat{\Sigma}\to\widehat{\Sigma}$ of the closed surface $\widehat{\Sigma}=F_0\cup_{\partial F_0} D^2$ satisfying $\widehat{h}^{2a}=\mathrm{id}_{\widehat{\Sigma}}$ whose mapping torus caps $\partial F_0\times\{s\}$ by $D^2\times\{s\}$ and is therefore diffeomorphic to $S^3_0(J)$.

Because $H_1(Y(J);\Z)$ has finite order $a$ while $\Z$ is torsion-free, the map $\alpha\colon\pi_1(M(J))\to\Z$ coincides with $\frac{1}{2}\operatorname{lk}(-,J)|_{\pi_1(M(J))}$. Hence the $N$-fold cyclic cover $p\colon\widehat{M}\to M(J)$ classified by $\alpha\bmod N$ has fundamental group equal to the kernel of $\operatorname{lk}(-,J)\bmod 2N\colon \pi_1(S^3_0(J))\to\Z/2N\Z$, which is the $2N$-fold cyclic cover of the mapping torus $S^3_0(J)$, namely the mapping torus of $\widehat{h}^{2N}$. Since $a\mid N$, we have $2a\mid 2N$, so $\widehat{h}^{2N}=\mathrm{id}_{\widehat{\Sigma}}$ and $\widehat{M}\cong \widehat{\Sigma}\times S^1$. Mirroring $S^3$ gives the same product structure for $T(2,-a)$.

Equip $M=M(J)$ with a Riemannian metric and $\widehat{M}$ with the pulled-back metric, on which the cyclic deck group $\Z/N\Z$ acts by isometries. For any two one-dimensional unitary representations $\beta,\gamma\colon\pi_1(M)\to\mathrm{U}(1)$, the untwisted $\eta$-terms cancel in $\rho(M,\beta\xi^{j\alpha})-\rho(M,\gamma\xi^{j\alpha})=\eta_{\beta\xi^{j\alpha}}(M)-\eta_{\gamma\xi^{j\alpha}}(M)$. Decomposing differential forms on $\widehat{M}$ into $\Z/N\Z$-eigenspaces identifies the odd signature operator of $p^*\beta$ on $\widehat{M}$ with the orthogonal direct sum of the odd signature operators of $\beta\xi^{j\alpha}$ ($0\le j<N$) on $M$, and similarly for $\gamma$. Summing the eta series in their common half-plane of absolute convergence and continuing to zero gives
\begin{equation}\label{eq:eta-cover-sum}
  \sum_{j=0}^{N-1}\big(\rho(M,\beta\xi^{j\alpha})-\rho(M,\gamma\xi^{j\alpha})\big)
  = \rho(\widehat{M},p^*\beta) - \rho(\widehat{M},p^*\gamma).
\end{equation}
Since $\widehat{M}\cong\widehat{\Sigma}\times S^1$ with $\widehat{\Sigma}$ a closed oriented surface, Toffoli~\cite[Proposition~2.7]{Toffoli2022} gives $\rho(\widehat{M},p^*\beta)=\rho(\widehat{M},p^*\gamma)=0$. Taking $\beta=z^d t^\alpha$ and $\gamma=t^\alpha$ yields~\eqref{eq:torus-average}.

For~(ii), an orientation-reversing reflection of $S^3$ carries $T(2,a)$ to $T(2,-a)$ and induces an orientation-reversing diffeomorphism $M(T(2,a))\xrightarrow{\sim} M(T(2,-a))$ pulling $\alpha$ back to $\pm\alpha$. Complex conjugation of a unitary representation preserves real signature spectra (and twisted four-manifold intersection eigenvalues), while reversing ambient orientation negates $\rho$~\cite[Equation~(2.1)]{Toffoli2022}, so $R_{T(2,-a)}(0,\tau)=\rho(-M(T(2,a)),\tau^{\pm\alpha})=-R_{T(2,a)}(0,\tau)$ for every $\tau\in\T$. When $t^N\ne 1$, we have $\xi^j t\ne 1$ for all $0\le j<N$, so Lemma~\ref{lem:vanishing-additivity}(ii) expands $R_{K_0}(d^0,\xi^j t)=\sum_{i=0}^{r-1} R_{T(2,n_i)}(d^0_i,\xi^j t)$, and summing over $j$ using~\eqref{eq:torus-average} cancels each $+a$ summand against a $-a$ summand.
\end{proof}

\section{The drilled pretzel diagram and Dehn filling jump}\label{sec:filling}

\subsection{Diagram conventions and dihedral characters}\label{subsec:characters}
In $K_c=P(n_0,\dots,n_{r-1},2c)$, replacing the even twist $2c$ by $0$ closes the row of $r$ odd twist boxes by two parallel untwisted vertical strands, so two-spheres separating adjacent odd boxes decompose $K_0=\#_{i=0}^{r-1} T(2,n_i)$ as a connected sum of two-bridge torus knots (with opposite signs giving mirror summands).

Label the top horizontal bridges $l_0,\dots,l_r$ in cyclic order, with $l_i$ running between the top right of box $i-1$ and the top left of box $i$ (indices modulo $r+1$, so $l_{r+1}=l_0$). Relative to a basepoint above the diagram plane, the downward puncture loops entering the top of box $i$ ($0\le i\le r$) are $(l_i,l_{i+1}^{-1})$. Fix the positive half-twist braid action on downward puncture pairs by
\begin{equation}\label{eq:braid-step}
  \mathcal{B}(L,R) = (LR\inv{L},\, L), \qquad \inv{\mathcal{B}}(L,R) = (R,\, \inv{R}LR).
\end{equation}
Because each odd box interchanges left and right strands while $r$ is even, tracing the knot with $l_0$ positive alternates the bridge linking numbers $\operatorname{lk}(l_i,K_c)=s_i:=(-1)^i$. Thus in each odd box $i$ ($0\le i<r$) the two strands are parallel and both downward puncture loops $(l_i,l_{i+1}^{-1})$ have meridional exponent $s_i=(-1)^i$, whereas in the even box $r$ ($s_r=+1$) the two strands are antiparallel, with downward loops $(l_r,\inv{l_0})$ of meridional exponents $+1$ and $-1$. Bottom bridges splice the inverse of the bottom-right downward loop of box $i-1$ to the bottom-left downward loop of box~$i$.

Killing the square of a meridian in $\pi_1(S^3\setminus K_c)$ produces a split extension $\pi_1(Y(K_c))\rtimes\langle l_0\rangle$ with $l_0^2=1$. Since $l_0(l_0 l_i)\inv{l_0}=l_i l_0=(l_0 l_i)^{-1}$, the products $l_0l_i$ generate the even-word subgroup and conjugation by $l_0$ acts as $-1$ on $H_1(Y(K_c);\Z)$. Consequently, homomorphisms $H_1(Y(K_c);\Z)\to A$ into any abelian group $A$ stand in canonical bijection with normalized dihedral colorings $l_i\mapsto (x_i,1)\in A\rtimes_{-1}(\Z/2\Z)$ satisfying $x_0=0$. Writing $d_i=x_{i+1}-x_i$ ($0\le i<r$) and $d_e=x_0-x_r=-x_r$, one application of $\mathcal{B}$ in $A\rtimes_{-1}(\Z/2\Z)$ sends $((x_i,1),(x_{i+1},1))$ to $((x_i-d_i,1),(x_{i+1}-d_i,1))$, shifting both colors by $-d_i$. Bottom splicing across all $r+1$ boxes therefore identifies $\Hom(H_1(Y(K_c);\Z),A)$ with the solutions in $A$ to
\begin{equation}\label{eq:colors}
  n_i d_i = 2c\, d_e = h \quad (0\le i<r),
  \qquad
  \sum_{i=0}^{r-1} d_i + d_e = 0.
\end{equation}
By Pontryagin duality (or universal presentation over all $A$),~\eqref{eq:colors} also presents $H_1(Y(K_c);\Z)$ on jump generators $d_0,\dots,d_{r-1},d_e,h$, including at $c=0$. Eliminating the odd generators over $\Q$ when the odd list is balanced ($\sum_{i=0}^{r-1} 1/n_i=0$) gives the finite homology order
\begin{equation}\label{eq:det}
  \big|H_1(Y(K_c);\Z)\big|
  = \left|\left(\prod_{i=0}^{r-1} n_i\right)\!\left(1 + 2c\sum_{i=0}^{r-1}\frac{1}{n_i}\right)\right|
  = \prod_{i=0}^{r-1} |n_i|
\end{equation}
for every integer $c\in\Z$, independent of~$c$.

Now specialize~\eqref{eq:colors} to $A=\F_q$ for an odd prime $q$ dividing at least one $|n_i|$, so that $s:=\#\{0\le i<r : q\mid n_i\}$ is a positive even integer. Picking any index with $q\mid n_i$ forces $h=0\in\F_q$, and then $d_i=0$ whenever $q\nmid n_i$. Every character $d\in\Hom(H_1(Y(K_c);\Z),\F_q)$ also satisfies~\eqref{eq:colors} at $c=0$, defining a character $d^0$ on $H_1(Y(K_0);\Z)$ with the same odd jumps $(d_0,\dots,d_{r-1})$. The dimension of the character space on $Y(K_c)$ is
\begin{equation}\label{eq:char-dim}
  \dim_{\F_q}\Hom\big(H_1(Y(K_c);\Z),\F_q\big) =
  \begin{cases}
    s-1, & q\nmid c,\\
    s,   & q\mid c.
  \end{cases}
\end{equation}
We call a character $d$ \emph{closed} if $x_r=0$ (equivalently $d_e=0$, which holds automatically when $q\nmid c$).

\subsection{Drilled collar coordinates and the induced unitary system}\label{subsec:collar}
In the untwisted diagram $K_0$, let $g\subset S^3\setminus K_0$ be an unknotted crossing circle encircling the two antiparallel vertical strands of the empty $r$-th box. Representing the empty box as a twice-punctured disk times an interval, push $g$ into an annular collar of the outer disk boundary at mid-height (Figure~\ref{fig:collar}). The drilled collar is $S^1\times R^\circ$, where the $S^1$-factor is parallel to the outer boundary word $U:=l_r\inv{l_0}$ (giving the preferred zero-framed disk longitude $\lambda_g=U$ of~$g$ in $S^3$) and $R^\circ$ is a rectangle with one interior hole. Transport both puncture loops from the same outer basepoint. Let $\gamma_o$ run down the outer edge and let $\gamma_i$ run across the top, down the inner edge and back across the bottom. Base both at the top end of $\gamma_o$. The based loop $y=\gamma_o\gamma_i^{-1}$ is a meridian of the hole. The inner transport identifies the top and bottom loops in the product tangle. Thus in the outer transport the bottom downward puncture loops of the drilled box are $(y l_r \inv{y},\, y\inv{l_0}\inv{y})$ and gluing the collar to the inner product along its annulus by Seifert--van Kampen adds only the generator $y$ and the torus commutation relation $[y,U]=1$. Because $\mathcal{B}^{2c}(l_r,\inv{l_0})=(U^c l_r U^{-c},\, U^c \inv{l_0} U^{-c})$, Dehn filling along $y-cU$ sets $y=U^c$. Geometrically cut the filled rectangle along an arc connecting its inner and outer paths. The gluing shears their circle coordinates by $c$ turns, since a loop around the hole now travels $c$ times in the $U$ direction. Equivalently the inner twice-punctured disk makes $c$ full turns relative to the outside. This is also the usual unit-numerator surgery on an unknot. In the convention~\eqref{eq:braid-step} it inserts $2c$ half-twists and converts $(S^3,K_0)$ into $(S^3,K_c)$ while preserving the zero-framing of the knot because $\operatorname{lk}(g,K_0)=0$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,scale=.86,>=stealth]
\fill[black!7] (0,0) circle (1.44);
\fill[white] (0,0) circle (.94);
\draw (0,0) circle (1.44);
\draw[densely dotted] (0,0) circle (.94);
\draw[very thick,->] (22:1.19) arc(22:370:1.19);
\node[right] at (1.50,.35) {$U$};
\fill (-.43,0) circle (2pt) node[below=2pt] {$l_r$};
\fill (.43,0) circle (2pt) node[below=2pt] {$\inv{l_0}$};
\node at (0,-1.88) {Twice-punctured disk};
\begin{scope}[xshift=6cm]
\fill[black!7] (-1.55,-1.31) rectangle (1.55,1.31);
\draw (-1.55,-1.31) rectangle (1.55,1.31);
\filldraw[fill=white] (0,0) circle (.35);
\draw[->,thick] (-1.55,1.25)--(-1.55,-1.25);
\draw[->,thick] (1.55,1.25)--(1.55,-1.25);
\draw[<-,thick] (40:.62) arc(40:352:.62);
\node at (.87,.13) {$y$};
\node[left] at (-1.61,0) {inner};
\node[right] at (1.61,0) {outer};
\node at (0,-1.88) {Collar at fixed $S^1$ coordinate};
\end{scope}
\end{tikzpicture}
\caption{Drilling the crossing circle $g$ in the shaded annular collar of the empty $r$-th box. Left: the $S^1$-factor $U=l_r\inv{l_0}$ parallel to the outer boundary of the twice-punctured disk. Right: comparing inner and outer vertical paths at fixed $S^1$-coordinate conjugates both puncture loops by the meridian~$y$.}\label{fig:collar}
\end{figure}

Since $\operatorname{lk}(g,K_0)=0$, the circle $g$ lifts to two disjoint circles $g_1,g_2$ in $E_2(K_0)\subset M(K_0)$, with zero free coordinate $\alpha(g_1)=\alpha(g_2)=0$. Let $X:=M(K_0)\setminus\operatorname{int}\nu(g_1\cup g_2)$ be their exterior in $M(K_0)$, with oriented boundary $\partial X=T_1\sqcup T_2$ and lifted peripheral coordinates $(\mu_1,\lambda_1)$ and $(\mu_2,\lambda_2)$ projecting to $(y,U)$. Write $V_0$ and $V_c$ for the pairs of solid tori filling $\partial X$ along the slopes $\mu_j$ and $\mu_j-c\lambda_j$ ($j=1,2$) to produce $M(K_0)=X\cup_{\partial X} V_0$ and $M(K_c)=X\cup_{\partial X} V_c$, respectively. Set
\begin{equation}\label{eq:boundary-pairing}
  \mu_j \cdot_{\partial X} \lambda_j = -\eps \qquad (j=1,2),
\end{equation}
where $\eps\in\{+1,-1\}$ is defined by this equality. It is the same on the two tori because the deck transformation preserves orientation and the lifted coordinates. For the usual positive meridian and oriented longitude on a link exterior the product is $-1$~\cite[Equation~(4.1)]{Toffoli2022}. Here transport fixes the meridian direction. We keep its sign symbolic in \emph{both} the Maslov form and the lens-space orientation.

For $u=e^{i\theta}$ with $\theta\in(0,\pi)$ and $t=u^2\in\T\setminus\{1\}$, define the $2\times 2$ unitary representation on the drilled knot-and-circle exterior in $S^3$ by
\begin{equation}\label{eq:induced-rep}
  E_x = \begin{pmatrix} 0 & z^x \\ z^{-x} & 0 \end{pmatrix},
  \qquad
  l_i \longmapsto u^{(-1)^i} E_{x_i} \quad (0\le i\le r),
  \qquad
  y \longmapsto I_2.
\end{equation}
Because $E_x E_{x'}=\operatorname{diag}(z^{x-x'},z^{-(x-x')})$ and $l_0^2\mapsto u^2 I_2=t I_2$,~\eqref{eq:induced-rep} is the Shapiro-induced representation of the one-dimensional line system $\beta:=z^d t^\alpha$ from the two-fold cover. Indeed the index-two subgroup acts diagonally, the first line has this character on every even word, and $l_0$ takes it to the second line. These two lines in the fiber are the sheet bases. Their phases depend on the paths to the lifts. Use the same paths for $\mu_j$ and $\lambda_j$. Moreover, $U=l_r\inv{l_0}$ maps to $(u E_{x_r})(u E_0)^{-1}=E_{x_r}E_0=\operatorname{diag}(z^{x_r},z^{-x_r})$, so $U^c=\operatorname{diag}(z^{c x_r},z^{-c x_r})=I_2$ for every solution of~\eqref{eq:colors} over $\F_q$ because $q$ is odd and $2c x_r=-2c d_e=0$ in $\F_q$. Thus $y\mapsto I_2$ is compatible with both fillings $y=1$ ($V_0$) and $y=U^c$ ($V_c$), and $\beta|_{X}$ is the common restriction of the line systems on $M(K_0)$ and $M(K_c)$. Because $\tilde{\mu}_{K_0}$ acts by $t\ne 1$, both the boundary torus $T_{K_0}$ of $E_2(K_0)$ and the longitudinal zero-surgery solid torus are twisted acyclic, so twisted homology and cohomology of $X$ agree with those of $X^\circ:=E_2(K_0)\setminus\operatorname{int}\nu(g_1\cup g_2)$ and are computed downstairs via~\eqref{eq:induced-rep}.

\subsection{The untwisted boundary Lagrangian}\label{subsec:ordinary-kernel}
For a compact oriented three-manifold $P$ with boundary, write $V(P)=\ker(H_1(\partial P;\C)\to H_1(P;\C))$, and write $V_\beta(P)=\ker(H_1(\partial P;\C_\beta)\to H_1(P;\C_\beta))$ for local coefficients~\cite[Definition~3.5]{Toffoli2022}.

\begin{lemma}[Untwisted kernel on balanced diagrams]\label{lem:ordinary-kernel}
If $(n_0,\dots,n_{r-1})$ is balanced, then
\begin{equation}\label{eq:ordinary-kernel}
  V(X) = \Span_{\C}(\lambda_1,\lambda_2) \subset H_1(\partial X;\C).
\end{equation}
\end{lemma}

\begin{proof}
Work first in $Y^\circ:=Y(K_0)\setminus\operatorname{int}\nu(g_1\cup g_2)$, obtained from $X^\circ=E_2(K_0)\setminus\operatorname{int}\nu(g_1\cup g_2)$ by meridional filling along $\tilde{\mu}_{K_0}$ on $T_{K_0}$. Since $Y(K_0)$ is a rational homology three-sphere by~\eqref{eq:det}, excision and duality show that $\mu_1,\mu_2$ form a $\Q$-basis of $H_1(Y^\circ;\Q)$, so $\lambda_j=\sum_{k=1}^2 C_{kj}\mu_k$ in $H_1(Y^\circ;\Q)$ for a rational matrix $C=(C_{kj})$. It is symmetric since the classes $\lambda_j-\sum_k C_{kj}\mu_k$ lie in the isotropic boundary kernel and both tori have the same intersection sign. For every $c\in\Z$, Mayer--Vietoris on $Y(K_c)=Y^\circ\cup_{\partial X} V_c$ gives $H_1(Y(K_c);\Z)\cong H_1(Y^\circ;\Z)/L_c$, where $L_c=\langle \mu_1-c\lambda_1,\mu_2-c\lambda_2\rangle$. Write $T=\operatorname{Tors} H_1(Y^\circ;\Z)$ and $F=H_1(Y^\circ;\Z)/T\cong\Z^2$. Because $H_1(Y(K_c);\Z)$ is finite by~\eqref{eq:det}, the image $\bar{L}_c$ of $L_c$ in $F$ has rank~$2$; since $L_c$ is two-generated, the surjection $L_c\to\bar{L}_c\cong\Z^2$ is an isomorphism, forcing $L_c\cap T=0$. By the Snake Lemma, $0\to T\to H_1(Y^\circ;\Z)/L_c\to F/\bar{L}_c\to 0$ is exact, so $|H_1(Y(K_c);\Z)|=|T|\cdot[F:\bar{L}_0]\cdot|\det(I_2-cC)|=|H_1(Y(K_0);\Z)|\cdot|\det(I_2-cC)|$. Comparing with~\eqref{eq:det} gives $|\det(I_2-cC)|=1$ for every $c\in\Z$. Thus the polynomial $\det(I_2-cC)=1-(\operatorname{tr} C)c+(\det C)c^2$ is identically~$1$, and since $C$ is real symmetric its eigenvalues vanish, so $C=0$ and $\lambda_1=\lambda_2=0$ in $H_1(Y^\circ;\Q)$.

Passing back to $X^\circ$, since $H_1(Y^\circ;\Q)\cong H_1(X^\circ;\Q)/\Q\langle\tilde{\mu}_{K_0}\rangle$, we have $\lambda_j=a_j\tilde{\mu}_{K_0}$ in $H_1(X^\circ;\Q)$ for some $a_1,a_2\in\Q$. Restricting the free-coordinate homomorphism $\alpha\colon H_1(E_2(K_0);\Q)\to\Q$ to $X^\circ\hookrightarrow E_2(K_0)$ gives $\alpha(\tilde{\mu}_{K_0})=1$ whereas $\alpha(\lambda_j)=\frac{1}{2}\operatorname{lk}(U,K_0)=0$, forcing $a_1=a_2=0$. Hence $\lambda_1=\lambda_2=0$ in $H_1(X^\circ;\Q)$ and therefore in $H_1(X;\Q)$. Since $V(X)$ is Lagrangian in the four-dimensional symplectic space $H_1(\partial X;\C)$, $\dim_{\C} V(X)=2$ and~\eqref{eq:ordinary-kernel} follows.
\end{proof}

\subsection{The twisted boundary Lagrangian for closed characters}\label{subsec:twisted-kernel}
Now let $d$ be a closed character ($x_r=0$), so both $\mu_j$ and $\lambda_j$ act trivially under $\beta$. Work at angles $\theta\in(0,\pi)$ avoiding the finite set of roots of $\sin(a\theta)=0$ ($a\in\Ai$).

\begin{lemma}[Box-transfer calculation and twisted graph]\label{lem:twisted-kernel}
Let $d$ be a closed character ($x_r=0$) and $\theta\in(0,\pi)$ be such that $\sin(a\theta)\ne 0$ for all $a\in\Ai$. For $0\le i<r$, set $a_i=|n_i|$, $h_i=(x_i+x_{i+1})/2\in\F_q$, and $C_i=z^{d_i/2}+z^{-d_i/2}\in\mathbb{R}$ (with division by $2$ in $\F_q$), and define the Hermitian $2\times 2$ matrices
\begin{equation}\label{eq:Ti}
  T_i(\theta) := \frac{\big(C_i - 2\cos\theta\cos(a_i\theta)\big)I_2 + \big(2\cos\theta - C_i\cos(a_i\theta)\big)E_{h_i}}{4\sin\theta\sin(a_i\theta)},
\end{equation}
\begin{equation}\label{eq:Sd-Dd}
  S_d(\theta) := \sum_{i=0}^{r-1} \sgn(n_i)\, T_i(\theta),
  \qquad
  D_d(\theta) := (I_2-\ell)\, S_d(\theta)\, (I_2-\ell)^*,
\end{equation}
where $\ell=u E_0$. In suitable sheet bases of $H_1(\partial X;\C_\beta)\cong \C^2\oplus\C^2$ written in $(\mu,\lambda)$ coordinates,
\begin{equation}\label{eq:twisted-graph}
  V_\beta(X) = \big\{(D' b,\, b) : b\in\C^2\big\},
\end{equation}
where $D'$ is Hermitian and unitarily similar to $D_d(\theta)$.
\end{lemma}

\begin{proof}
Represent degree-one cocycles on the drilled exterior downstairs in~\eqref{eq:induced-rep} by column-vector crossed homomorphisms $\delta(gh)=\delta g + g\,\delta h$ (identifying each group element with its $2\times 2$ matrix). Since $\det(I_2-l_i)=1-u^{2s_i}\ne 0$, for any such loop $g$ with $I_2-g$ invertible set $X_g=(I_2-g)^{-1}\delta g = X_{\inv{g}}$, $X_i=X_{l_i}$ ($0\le i\le r$, $X_{r+1}=X_0$), and $D_i=X_{i+1}-X_i$; adding a constant vector to all $X_i$ and zero to $\delta y$ is a coboundary.

Following~\cite[Proposition~3.1]{CraneBW2026}, consider an odd box $n_i=2k+1$ ($0\le i<r$) with top downward matrices $L=l_i=u^{s_i}E_{x_i}$, $R=\inv{l_{i+1}}=u^{s_i}E_{x_{i+1}}$, and $P=LR$. By~\eqref{eq:colors}, the bottom downward loops evaluate back to the matrices $(L,R)$; write their normalized position vectors as $X_i^{\mathrm{BL}}=X_i+A_i D_i$ and $X_i^{\mathrm{BR}}=X_{i+1}+\widetilde{B}_i D_i=X_i+(I_2+\widetilde{B}_i)D_i$. Differentiating equality of the top and bottom products $L_{\mathrm{bot}}R_{\mathrm{bot}}=LR$ reads $(I_2-L)A_i D_i + L(I_2-R)(I_2+\widetilde{B}_i)D_i = L(I_2-R)D_i$, so $(\inv{L}-I_2)A_i = (R-I_2)\widetilde{B}_i =: J_i$. At an internal bottom bridge ($1\le i<r$), the bottom-right downward loop of box $i-1$ (matrix $R_{i-1}=\inv{l_i}$) is spliced to the inverse of the bottom-left downward loop of box $i$ (matrix $L_i=l_i$), and since $X_g=X_{\inv{g}}$ we have $X_i^{\mathrm{BL}}=X_{i-1}^{\mathrm{BR}}$. Multiplying $X_i^{\mathrm{BL}}-X_i = X_{i-1}^{\mathrm{BR}}-X_i$ by $\inv{l_i}-I_2 = R_{i-1}-I_2 = \inv{L_i}-I_2$ equates $J_i D_i = J_{i-1} D_{i-1} =: Y$ to a single vector $Y\in\C^2$ independent of $0\le i<r$.

To compute $J_i$, translate by a coboundary so $X_i=0$, giving $\delta L=0$, $\delta R=(I_2-R)D_i$, and $\delta P=L(I_2-R)D_i$. Iteration of~\eqref{eq:braid-step} expresses the bottom-left loop as $P^{k+1}\inv{L}P^{-k}$, whose matrix equals $L$. Setting $S_k=(I_2-P^k)(I_2-P)^{-1}$ (for all $k\in\Z$, since $P^{a_i}=u^{2s_i a_i}I_2$ by~\eqref{eq:colors} and $u^{2a_i}\ne1$), differentiation yields $\delta(P^{k+1}\inv{L}P^{-k})=\big((I_2-L)S_k+P^k\big)\delta P$, so
\begin{equation}\label{eq:Ji-raw}
  J_i = \inv{L}\big((I_2-L)S_k + P^k\big)L(I_2-R).
\end{equation}
Since $P^{k+1}=L P^k L$ as matrices, multiplying $(I_2-L)S_k+P^k$ on the right by $I_2-P$ gives $(I_2-L)(I_2-P^k)+P^k(I_2-P)=I_2-L+L P^k-P^{k+1}=(I_2+L P^k)(I_2-L)$. Substituting $\inv{L}(I_2-P)=(\inv{L}-I_2)+(I_2-R)$ and inverting gives
\begin{equation}\label{eq:Ji-inv}
  \inv{J_i} = \big((I_2-R)^{-1} + (I_2-L)^{-1} - I_2\big)(I_2 + P^k L)^{-1}
            = \tfrac{1}{2}s_i D_{x_i,x_{i+1}} + \sgn(n_i)\, T_i(\theta),
\end{equation}
where $D_{x,y}=\big((1+u^2)I_2+u(E_x+E_y)\big)/(1-u^2)$, using $P^k L=u^{s_i n_i}E_{h_i}$ and $E_{x_i}+E_{x_{i+1}}=C_i E_{h_i}$. In detail, the first factor is $s_i D_{x_i,x_{i+1}}$. For an involution $E$,
\[
 (I_2+e^{i\phi}E)^{-1}
 =\tfrac12\big((1+i\cot\phi)I_2-i\csc\phi\, E\big).
\]
Take $\phi=s_i n_i\theta$ and $E=E_{h_i}$. Since
$D_{x_i,x_{i+1}}=i(2\cos\theta\,I_2+C_i E_{h_i})/(2\sin\theta)$,
the product gives exactly the two terms displayed. Summing~\eqref{eq:Ji-inv} over $0\le i<r$, the first terms $\frac{1}{2}(-1)^i D_{x_i,x_{i+1}}$ telescope to zero because $r$ is even and $x_0=x_r$, leaving $\sum_{i=0}^{r-1}\inv{J_i}=S_d(\theta)$.

In the drilled $r$-th box, $x_r=x_0=0$, so $l_r$ and $l_0$ both have matrix $\ell=u E_0$, while $y\mapsto I_2$. Differentiating $L_{r,\mathrm{bot}}=y l_r \inv{y}$ and $R_{r,\mathrm{bot}}=y\inv{l_0}\inv{y}$ adds $(I_2-\ell)\delta y$ and $(I_2-\inv{\ell})\delta y$, shifting both normalized positions by $\delta y$; matching bottom splices gives $(\inv{\ell}-I_2)\delta y = Y$. Summing $D_i=\inv{J_i}Y$ over $0\le i<r$ gives $X_r-X_0 = S_d(\theta)(\inv{\ell}-I_2)\delta y$, and differentiating $U=l_r\inv{l_0}$ (using $\delta(l_0^{-1})=-\ell^{-1}\delta l_0$) gives
\begin{equation}\label{eq:cocycle-graph}
  \delta U = (I_2-\ell)(X_r-X_0) = -(I_2-\ell)S_d(\theta)(I_2-\inv{\ell})\,\delta y = -D_d(\theta)\,\delta y,
\end{equation}
since $\inv{\ell}=\ell^*$ for unitary $\ell$. Conversely, for every $\delta y\in\C^2$, setting $X_0=0$ and $X_{i+1}=X_i+\inv{J_i}(\inv{\ell}-I_2)\delta y$ uniquely solves all box equations, and $[y,U]=1$ imposes no extra constraint since $y,U\mapsto I_2$. In particular~\eqref{eq:cocycle-graph} gives the entire restriction image for cohomology with coefficients in $\C_\beta$ by induction from the cover. On each boundary torus the line system is trivial. A change of the sheet bases is the same unitary change $B$ in both coordinates, so the image is $(v,-D'v)$ with $D'=BD_dB^*$. For the dual line $\C_{\beta^{-1}}$ the image is its complex conjugate, by conjugating the cocycles. A homology vector $(a,b)$ for $\C_\beta$ annihilates these dual cochains exactly when
\[
       v^* a-(D'v)^* b=0 \quad \text{for all }v\in\C^2.
\]
By finite-dimensional duality this annihilator is the homology kernel. Since $D'$ is Hermitian, this says $a=D'b$ and proves~\eqref{eq:twisted-graph}.
\end{proof}

\subsection{The rho-invariant jump between fillings}\label{subsec:rho-jump}
For a closed character $d$, define the $2\times 2$ Hermitian matrix
\begin{equation}\label{eq:Je-Ld}
  J_e(\theta) := c(I_2-\ell)(I_2-\ell)^* = 2c(I_2-\cos\theta\, E_0),
  \qquad
  L_d(\theta) := \inv{J_e(\theta)} + S_d(\theta).
\end{equation}
For a nonclosed character ($x_r\ne 0$, which occurs only when $q\mid c$), let $\eta\in(0,1)$ be the unique representative of $x_r/q\pmod 1$.

\begin{proposition}[Two-filling rho jump]\label{prop:rho-jump}
Let $(n_0,\dots,n_{r-1})$ be balanced. For every $\F_q$-character $d$ on $H_1(Y(K_c);\Z)$ and every $t=e^{2i\theta}\in\T$ with $\theta\in(0,\pi)$ and $\sin(a\theta)\ne 0$ for all $a\in\Ai$,
\begin{equation}\label{eq:rho-jump}
  R_{K_c}(d,t) - R_{K_0}(d^0,t) = \eps
  \begin{cases}
    \sig L_d(\theta) - 2\sgn(c), & x_r = 0,\\[3pt]
    -4c\,\eta(1-\eta),           & x_r \ne 0,
  \end{cases}
\end{equation}
where $\sig$ denotes the number of positive eigenvalues minus the number of negative eigenvalues. In particular, across all characters $d$ on a fixed diagram $K_c$, every nonzero difference in~\eqref{eq:rho-jump} has the same sign $-\eps\sgn(c)$, and the case $x_r\ne 0$ is strictly nonzero.
\end{proposition}

\begin{proof}
Apply Toffoli's cut-and-paste theorem~\cite[Theorem~3.9]{Toffoli2022} to $M(K_c)=X\cup_{\partial X} V_c$ and $M(K_0)=X\cup_{\partial X} V_0$ (taking $X_1=X$, $X_0=V_0$, $X_2=V_c$, and rank $n=1$):
\begin{equation}\label{eq:toffoli-cut}
\begin{split}
  R_{K_c}(d,t) - R_{K_0}(d^0,t)
  &= \rho\big(-V_0\cup_{\partial X} V_c,\, \beta\big)
     + \tau\big(V_\beta(V_0), V_\beta(X), V_\beta(V_c)\big)\\
  &\quad - \tau\big(V(V_0), V(X), V(V_c)\big).
\end{split}
\end{equation}
On each boundary component $T_j\subset\partial X$ ($j=1,2$), the untwisted Lagrangians are $\Span(\mu_j)$, $\Span(\lambda_j)$ (by Lemma~\ref{lem:ordinary-kernel}), and $\Span(\mu_j-c\lambda_j)$. Decomposing $\mu_j-c\lambda_j=\mu_j+(-c\lambda_j)$, Toffoli's Maslov form~\cite[Definition~3.1 and Example~3.3]{Toffoli2022} evaluates by~\eqref{eq:boundary-pairing} to $\mu_j\cdot_{\partial X}(-c\lambda_j)=\eps c$, of signature $\eps\sgn(c)$ on each component; thus $\tau(V(V_0),V(X),V(V_c))=2\eps\sgn(c)$.

Suppose first that $x_r=0$. Then $\beta$ is trivial on $-V_0\cup_{\partial X} V_c$, so its $\rho$-invariant vanishes. On $\partial X$, the twisted Lagrangians in $(\mu,\lambda)$ coordinates are $\{(a,0):a\in\C^2\}$, $\{(D' b,b):b\in\C^2\}$ (Lemma~\ref{lem:twisted-kernel}), and $\{(v,-cv):v\in\C^2\}$. Decomposing $(v,-cv)=\big((I_2+cD')v,0\big)+\big(-cD'v,-cv\big)$, the Maslov Hermitian form~\cite[Definition~3.1]{Toffoli2022} pairs the first summand against the second under~\eqref{eq:boundary-pairing} to give
\[
  -\eps\big((I_2+cD')v\big)^*(-cv) = \eps c^2\, v^*\big(D' + c^{-1}I_2\big)v.
\]
Since $c^2>0$, $D'$ is unitarily similar to $D_d(\theta)$, and $D_d(\theta)+c^{-1}I_2=(I_2-\ell)L_d(\theta)(I_2-\ell)^*$ with $\det(I_2-\ell)=1-u^2\ne 0$, Sylvester's law of inertia gives $\tau(V_\beta(V_0),V_\beta(X),V_\beta(V_c))=\eps\sig L_d(\theta)$. Subtracting $2\eps\sgn(c)$ yields the first line of~\eqref{eq:rho-jump}.

Suppose next that $x_r\ne 0$ (so $q\mid c$). Then $\beta(\lambda_1)=z^{x_r}\ne 1$ and $\beta(\lambda_2)=z^{-x_r}\ne 1$, so $H_1(\partial X;\C_\beta)=0$~\cite[Remark~4.2]{Toffoli2022} and $\tau(V_\beta(V_0),V_\beta(X),V_\beta(V_c))=0$. On each component of $Y_1:=-V_0$, whose oriented boundary $\partial (Y_1)_j=T_j$ has $\mu_j\cdot_{\partial Y_1}(-\eps\lambda_j)=+1$, a positively oriented meridian--longitude pair is $(\mu_{(1)},\lambda_{(1)})=(\mu_j,-\eps\lambda_j)$. Choosing the meridian orientation of $Y_2:=V_c$ as $\mu_{(2)}=-\mu_j+c\lambda_j=-\mu_{(1)}+(-\eps c)\lambda_{(1)}$ matches Toffoli's gluing convention $f_*(\mu_{(2)})=-q_0\mu_{(1)}+p_0\lambda_{(1)}$ with $(p_0,q_0)=(-\eps c,1)$~\cite[Section~2.4]{Toffoli2022}, identifying $-V_0\cup_{\partial X} V_c\cong L(-\eps c,1)\sqcup L(-\eps c,1)$ with generator $[1]=[\lambda_{(1)}]=[-\eps\lambda_j]$. The holonomies on the two cores have normalized angles $\eta$ and $1-\eta$ in $(0,1)$, for both of which $\theta'(1-\theta')=\eta(1-\eta)>0$. For these nontrivial roots, by~\cite[Corollary~2.11]{Toffoli2022}, each lens space contributes $2(-\eps c)\eta(1-\eta)-\sgn(-\eps c)=-2\eps c\,\eta(1-\eta)+\eps\sgn(c)$. Summing the two components and subtracting $2\eps\sgn(c)$ cancels $+2\eps\sgn(c)$ and yields $-4\eps c\,\eta(1-\eta)$. Finally, $|\sig L_d(\theta)|\le 2$, so $\sig L_d(\theta)-2\sgn(c)$ is either $0$ or of sign $-\sgn(c)$, matching the sign of $-4c\,\eta(1-\eta)$.
\end{proof}

\begin{remark}[Ribbon controls and branched-cover sign calibration]\label{rem:sign-calibration}
Two algebraic checks test the relative signs in Lemma~\ref{lem:twisted-kernel} and Proposition~\ref{prop:rho-jump}. First, for $d=0$ on any balanced diagram (or for any closed character whose odd jumps cancel in opposite pairs along a noncrossing matching), matched partners share $a_i$, $C_i$, and $h_i$ with opposite $\sgn(n_i)$, so $S_d(\theta)\equiv 0$, $L_d(\theta)=\inv{J_e(\theta)}$ has signature $2\sgn(c)$, and~\eqref{eq:rho-jump} vanishes identically. Second, letting $\theta\to 0^+$ at $d=0$ on an arbitrary (not necessarily balanced) odd list restricts on the deck-odd eigenspace $v_-=(1,-1)^T$ ($E_0 v_-=-v_-$, $(I_2-\ell)(I_2-\ell)^*v_-\to 4v_-$) to $T_i(\theta)v_-=\frac{1-\cos\theta}{2\sin\theta}\frac{1+\cos(a_i\theta)}{\sin(a_i\theta)}v_-\to \frac{1}{2a_i}v_-$, whence $D_0(0)v_-=\big(2\sum_{i=0}^{r-1}1/n_i\big)v_-$. Formally comparing this limiting graph with the filling slope $\mu-c\lambda=0$ gives determinant $1+c\cdot 2\sum_{i=0}^{r-1}1/n_i$, matching~\eqref{eq:det} with the same sign of~$c$. This checks the coefficient of $c$ in the determinant ratio only. It neither specializes the acyclicity argument to $t=1$ nor determines the absolute orientation sign $\eps$.
\end{remark}

\section{Metabolizer rank, pole descent, and proofs of the concordance theorems}\label{sec:concordance-proofs}

\subsection{Characters on multiple copies and positive definiteness}\label{subsec:metabolizer}
Assume now that $J:=\#^m K_c$ ($m\ge 1$) is topologically slice or $(1.5)$-solvable, with $(n_0,\dots,n_{r-1})$ balanced, and fix an odd prime $q$ with $s=\#\{0\le i<r : q\mid n_i\}>0$. Let $G=H_1(Y(K_c);\Z)_{(q)}$ be the $q$-primary subgroup of $H_1(Y(K_c);\Z)$, so $H_1(Y(J);\Z)_{(q)}=G^m$. Let $A=R_{(q)}$ be the $q$-primary part of the metabolizer $R$ of Lemma~\ref{lem:vanishing-additivity}(i), and put
\begin{equation}\label{eq:W-def}
  W := \Hom(G^m/A,\,\F_q) \subset \Hom(G^m,\,\F_q).
\end{equation}
Because the linking pairing on $G^m$ is nonsingular and $A=A^\perp$, Pontryagin duality gives $G^m/A\cong\Hom(A,\Q/\Z)\cong A$, so $A$ and $G^m/A$ have equal minimal numbers of generators $\dim_{\F_q} W$. Subadditivity of generator rank across $0\to A\to G^m\to G^m/A\to 0$ together with~\eqref{eq:char-dim} gives
\begin{equation}\label{eq:dimbound}
  \dim_{\F_q} W \ge \tfrac{1}{2}\dim_{\F_q}\Hom(G^m,\F_q) \ge \tfrac{1}{2}m(s-1).
\end{equation}

Let $N=\prod_{a\in\Ai} a$ (an odd integer divisible by every $|n_i|$) and $\xi=\exp(2\pi i/N)$. For each $w'\in W$, write $d^{(j)}$ ($1\le j\le m$) for its restriction to the $j$-th copy of $K_c$. Choose the finite exceptional subset $E\subset\T$ so that $\T\setminus E$ is $\xi$-invariant, avoids $t=1$ and all roots of $\sin(a\theta)=0$ ($a\in\Ai$, $t=e^{2i\theta}$), and avoids $\bigcup_{w'\in W\setminus\{0\}} E_{w'}$ from Lemma~\ref{lem:vanishing-additivity}(i); because $W$ and $\langle\xi\rangle$ are finite, $\T\setminus E$ remains cofinite in $\T$. For $w'\in W\setminus\{0\}$ and $t=e^{2i\theta}\in\T\setminus E$, Lemma~\ref{lem:vanishing-additivity} gives $\sum_{l=0}^{N-1}\sum_{j=1}^m R_{K_c}(d^{(j)},\xi^l t)=0$. Subtracting $\sum_{j=1}^m\sum_{l=0}^{N-1} R_{K_0}((d^{(j)})^0,\xi^l t)=0$ (which vanishes separately on each copy by Lemma~\ref{lem:periodic-average}(ii)) yields
\begin{equation}\label{eq:sum-jumps-zero}
  \sum_{j=1}^m \sum_{l=0}^{N-1} \Big(R_{K_c}(d^{(j)},\xi^l t) - R_{K_0}\big((d^{(j)})^0,\xi^l t\big)\Big) = 0.
\end{equation}
By Proposition~\ref{prop:rho-jump}, every nonzero summand in~\eqref{eq:sum-jumps-zero} has the same sign $-\eps\sgn(c)$, so every summand vanishes individually. Because the second case of~\eqref{eq:rho-jump} is strictly nonzero, every restriction $d^{(j)}$ ($1\le j\le m$, $w'\in W$) is closed ($x_r^{(j)}=0$, including at $w'=0$), and at every angle $\theta$ with $e^{2i\theta}\in\T\setminus E$ the $2\times 2$ Hermitian matrix $L_{d^{(j)}}(\theta)$ satisfies $\sig L_{d^{(j)}}(\theta)=2\sgn(c)$; that is,
\begin{equation}\label{eq:pos-def}
  \sgn(c)\, L_{d^{(j)}}(\theta) \succ 0
  \qquad \big(w'\in W,\ 1\le j\le m,\ e^{2i\theta}\in\T\setminus E\big),
\end{equation}
meaning that both eigenvalues of $\sgn(c)\,L_{d^{(j)}}(\theta)$ are strictly positive.

\subsection{Two-stage pole descent and proof of Theorem~\ref{thm:prime-obstruction}}\label{subsec:pole-descent}
In a fixed copy $j\in\{1,\dots,m\}$, view the colors $x_i$, jumps $d_i=x_{i+1}-x_i$, and midpoints $h_i=(x_i+x_{i+1})/2$ as $\F_q$-linear functionals in $W^*=\Hom_{\F_q}(W,\F_q)$. On $(0,\pi)$, the term $\inv{J_e(\theta)}=\frac{1}{2c\sin^2\theta}(I_2+\cos\theta\, E_0)$ is real-analytic with positive diagonal entry $\frac{1}{2|c|\sin^2\theta}$ after multiplying by $\sgn(c)$. By balance of $(n_0,\dots,n_{r-1})$, the color-independent diagonal terms $\frac{-2\cos\theta\cos(a\theta)}{4\sin\theta\sin(a\theta)}$ in~\eqref{eq:Ti} cancel across opposite signs, so the $(1,1)$ entry of $S_{d^{(j)}}(\theta)$ is
\begin{equation}\label{eq:diag-sum}
\begin{split}
  \big(S_{d^{(j)}}(\theta)\big)_{11}
  &= \sum_{a\in\Ai} \frac{P_a(w')}{4\sin\theta\sin(a\theta)},\\
  P_a(w')
  &:= \sum_{|n_i|=a} \sgn(n_i)\,\big(z^{\frac{1}{2}d_i(w')} + z^{-\frac{1}{2}d_i(w')}\big).
\end{split}
\end{equation}
Because $\sgn(c)(L_{d^{(j)}}(\theta))_{11}>0$ on $(0,\pi)$ outside finitely many points, $(S_{d^{(j)}}(\theta))_{11}$ cannot have a nonzero simple pole in $(0,\pi)$. Take the largest length $a\in\Ai$ and set $\theta=\pi/a\in(0,\pi/3]$: for every smaller length $a'<a$, $0<a'\pi/a<\pi$ so $\sin(a'\pi/a)>0$, leaving only the simple zero of $\sin(a\theta)$ at $\pi/a$. Hence $P_a(w')=0$ for all $w'\in W$, which eliminates the entire $a$-summand from~\eqref{eq:diag-sum} at all angles $\theta\in(0,\pi)$ (even at $\pi/a'$ when $a'\mid a$). Descending through $\Ai$ proves $P_a\equiv 0$ on $W$ for every $a\in\Ai$.

Distinct functionals $f\in W^*$ define linearly independent characters $w'\mapsto z^{f(w')}$ on $W$. Grouping $\{f,-f\}$ in $P_a\equiv 0$ (with $f=0$ counted twice and its coefficient separately zero by character independence) pairs the $+a$ steps bijectively with the $-a$ steps so that each matched pair has equal jump up to sign in $W^*$. Since $d_i=0$ for $|n_i|\notin S_q$ and there are $s/2$ active pairs, the jumps of copy~$j$ span a subspace of $W^*$ of dimension at most $s/2$. Because every $d^{(j)}$ is closed ($d_e^{(j)}=0$), the functionals $\{d_i^{(j)} : 1\le j\le m,\, q\mid n_i\}$ separate points of $W$ and therefore span $W^*$. If every copy had jump rank at most $s/2-1$, then $\dim_{\F_q} W^*\le m(s/2-1)=\frac{1}{2}m(s-2)<\frac{1}{2}m(s-1)$, contradicting~\eqref{eq:dimbound}. Fix a copy $j_0$ whose jumps span a subspace of dimension $s/2$.

In copy $j_0$, let $e_1,\dots,e_{s/2}\in W^*$ be the jump functionals of the \emph{first} (earlier in $\{0,\dots,r-1\}$) box of each of the $s/2$ matched pairs in $S_q$. Since they span an $(s/2)$-dimensional space, $e_1,\dots,e_{s/2}$ are linearly independent over $\F_q$. The second box of pair $k$ has jump $\eps_k e_k$ ($\eps_k\in\{\pm 1\}$), and closure $x_r=0$ gives $0=\sum_{i=0}^{r-1} d_i=\sum_{k=1}^{s/2}(1+\eps_k)e_k$; linear independence and $2\ne 0$ in $\F_q$ force $\eps_k=-1$ for all $k$. Thus, in coordinates extending $(e_1,\dots,e_{s/2})$ to a basis of $W^*$, every vertex $x_i$ ($0\le i\le r$) is the $\{0,1\}$-indicator vector of the pairs currently open at index $i$, whereas the midpoint $h_i=(x_i+x_{i+1})/2$ of any step in pair $k$ has $k$-th coordinate $1/2\in\F_q$ and all other coordinates in $\{0,1\}$. Because $q$ is odd (including $q=3$, where $1/2\equiv 2\pmod 3$), $1/2\notin\{0,1\}$ in $\F_q$: no active midpoint can coincide with any vertex $x_{i'}$ or with a midpoint of any other pair $k'\ne k$.

With $P_a\equiv 0$ for all $a\in\Ai$, $S_{d^{(j_0)}}(\theta)$ is purely off-diagonal, and $\det L_{d^{(j_0)}}(\theta)>0$ forces its $(1,2)$ entry $(S_{d^{(j_0)}}(\theta))_{12}$ to be bounded near every point of $(0,\pi)$. Using $C_i z^{h_i}=z^{x_i}+z^{x_{i+1}}$ and $\cos(a\cdot\pi/a)=-1$ for odd $a$, descending again from the largest remaining length $a\in\Ai$ at $\theta=\pi/a$ yields the identity on $W$:
\begin{equation}\label{eq:offdiag-pole}
  \sum_{|n_i|=a} \sgn(n_i)\big(2\cos(\pi/a)\, z^{h_i} + z^{x_i} + z^{x_{i+1}}\big) = 0.
\end{equation}
If $a\in S_q$, the active midpoints $\{h_i:|n_i|=a\}$ are disjoint from all vertices $\{x_i,x_{i+1}\}$, and $2\cos(\pi/a)\ge 1>0$, so character independence forces each pair's two midpoints to coincide; having equal $a$, $C_i$, and $h_i$ with opposite $\sgn(n_i)$, the pair's complete matrix terms~\eqref{eq:Ti} cancel identically at all $\theta\in(0,\pi)$. If $a\in B_q$, then $x_i=h_i=x_{i+1}$ and $2\cos(\pi/a)+2\ge 3>0$, so at every vertex indicator $v\in\{0,1\}^{s/2}$ the $+a$ and $-a$ steps sitting at $x_i=v$ occur in equal numbers, again cancelling~\eqref{eq:Ti} identically at all $\theta\in(0,\pi)$. Thus the descent through all $a\in\Ai$ holds unconditionally.

Equal midpoints forbid any two active pairs $k\ne l$ from crossing, since the $l$-th coordinate of pair $k$'s two midpoints would be $0$ on one step and $1$ on the other. The noncrossing matching on $S_q$ defines a rooted nesting tree whose nodes correspond bijectively to the encountered open-pair indicator vectors $v\in\{0,1\}^{s/2}$ (with the empty vector $0$ at the root). At each leaf pair, the intervening subword belongs to $B_q$, sits at a single indicator vector $v$, has zero exponent sum for every $b\in B_q$, and therefore vanishes in $\Z^{B_q}$, allowing the surrounding active pair $\pm a$ to cancel in $F(S_q)*\Z^{B_q}$. Inducting from leaves to the root gives $\pi_q(w)=1$, proving Theorem~\ref{thm:prime-obstruction}. \hfill$\square$

\subsection{Proofs of Corollaries~\ref{cor:slice-ribbon} and~\ref{cor:independent-mutants}}\label{subsec:corollaries-proof}

\begin{proof}[Proof of Corollary~\ref{cor:slice-ribbon}]
Suppose first that $(n_0,\dots,n_{r-1})$ is balanced (so $\mu(a)=m(a)$ is even for all $a\in\Ai$) and that some positive connected sum $\#^m K_c$ is $(1.5)$-solvable (which holds in particular if $K_c$ has finite order in $\mathcal{C}_{\mathrm{top}}$, is topologically slice, is smoothly slice, or is ribbon~\cite[Remark~1.3]{COT2003}). By Theorem~\ref{thm:prime-obstruction}, $\pi_q(w)=1$ for every prime $q$. Under hypothesis~(a), Proposition~\ref{prop:minimal-word} immediately forces $w=1$ in $F(\Ai)$; under hypothesis~(b), Theorem~\ref{thm:split-criterion} likewise forces $w=1$ in $F(\Ai)$ (and when $r+1\le 15$, i.e.\ $r\le 14$, at most $\lfloor 14/6\rfloor=2$ labels can have $m(a)\ge 6$ and at most $\lfloor 14/4\rfloor=3$ labels can have $m(a)\ge 4$, so~(b) holds automatically).

Conversely, if $(n_0,\dots,n_{r-1})$ is balanced and $w=1$ in $F(\Ai)$, then the odd list contains an adjacent opposite pair $(a,-a)$ or $(-a,a)$ not straddling the even slot $2c$. Applying Lecuona's ribbon band move~\cite[Proposition~2.1 and Figure~1, pp.~2138--2139]{Lecuona2015} to that adjacent pair splits off a distant unknot and removes the pair. Iterating $r/2$ times reduces $K_c$ to the split union of $r/2$ unknots and the single-box diagram $P(2c)$, which is also an unknot; capping the $(r/2+1)$-component unlink by disjoint flat disks in $B^4$ and attaching the $r/2$ band saddles yields a smooth ribbon disk for $K_c$ in $B^4$.

Finally, if $(n_0,\dots,n_{r-1})$ is not assumed balanced in advance and $K_c$ is smoothly slice in $B^4$, then $(n_0,\dots,n_{r-1},2c)$ cannot lie in Lecuona's exceptional family or its mirror by Proposition~\ref{prop:exceptional-exclusion} (since every smoothly slice knot is algebraically slice and satisfies the Fox--Milnor theorem~\cite{FM1966}). Because $r+1$ is odd and $|n_i|\ge 3$, $|2c|\ge 2$, Lecuona~\cite[Theorem~1.1(2), p.~2136]{Lecuona2015} forces the multiset $\{n_0,\dots,n_{r-1},2c\}$ to reorder to $(q_0,q_1,-q_1,\dots,q_{r/2},-q_{r/2})$. By parity, the unique even entry $2c$ cannot pair with an odd entry and must be $q_0$, so $(n_0,\dots,n_{r-1})$ is balanced and the preceding equivalence gives $w=1$ and ribbonness.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:independent-mutants}]
Reordering $M_{p,c}=P(3,-5,p,-3,5,-p,2c)$ by Conway mutations to $P(3,-3,5,-5,p,-p,2c)$ yields a ribbon knot as above. Suppose $\sum_{p\in\mathcal{P}} m_p [M_{p,c}]$ ($m_p\in\Z$, $\mathcal{P}$ a finite set of primes at least~$7$, not all $m_p=0$) bounds a $(1.5)$-solution (in particular, if it vanishes in $\mathcal{C}_{\mathrm{top}}$). Pick $q\in\mathcal{P}$ with $m_q\ne 0$; taking the inverse of the whole relation if necessary (reverse mirrors of the knots and the oppositely oriented solution, preserving the Lagrangians and duality up to sign), assume $m:=m_q\ge 1$, and write $J=(\#^m M_{q,c})\# J'$ where $J'$ is a connected sum of copies of $\pm M_{p,c}$ for primes $p\in\mathcal{P}\setminus\{q\}$. By~\eqref{eq:det}, $|H_1(Y(\pm M_{p,c});\Z)|=3^2\cdot 5^2\cdot p^2=225p^2$ is coprime to $q$ for every $p\in\mathcal{P}\setminus\{q\}$ (regardless of whether $q\mid c$). Hence $H_1(Y(J);\Z)_{(q)}=H_1(Y(M_{q,c});\Z)_{(q)}^m$, and every $\F_q$-character on $H_1(Y(J);\Z)$ restricts to zero on every summand of $J'$. For each balanced knot $M_{p,c}$, Remark~\ref{rem:sign-calibration}, additivity and the pointwise mirror cancellation in the proof of Lemma~\ref{lem:periodic-average} give $R_{\pm M_{p,c}}(0,t)=0$ at generic $t\in\T$ (include the finitely many other summands in the exceptional set and close that set under the chosen roots of unity). Lemma~\ref{lem:vanishing-additivity} therefore reduces the vanishing sum on $W=\Hom(G^m/A,\F_q)$ to the $m$ positive copies of $M_{q,c}$ alone, and the proof of Theorem~\ref{thm:prime-obstruction} forces $\pi_q(w_{M_{q,c}})=1$ in $\langle [q]\rangle *\Z^{\{3,5\}}$. However, $\pi_q([3]\inv{[5]}[q]\inv{[3]}[5]\inv{[q]})=(1,-1)\cdot [q]\cdot(-1,1)\cdot\inv{[q]}$ has reduced free-product normal form of length~$4$, a contradiction.
\end{proof}

\section{Minimal words and the coprime-split theorem}\label{sec:words-proofs}

This section is completely independent of Sections~\ref{sec:average}--\ref{sec:concordance-proofs} and proves Proposition~\ref{prop:minimal-word} and Theorem~\ref{thm:split-criterion} purely within combinatorial group theory.

\subsection{Free-product normal forms and cyclic centralizers}\label{subsec:normal-forms}
Fix a finite set $\Ai$ of odd integers at least three. For each prime $q$, decompose the test group $G_q=F(S_q)*\Z^{B_q}$ of~\eqref{eq:pi-q} as the free product $\big({*}_{s\in S_q}\langle [s]\rangle\big)*\Z^{B_q}$ of torsion-free abelian factors, each of which injects into $G_q^{\mathrm{ab}}\cong\Z^{\Ai}$. We recall three consequences of the normal form theorem for free products~\cite[Chapter~IV, Section~1]{LS2001}.
\begin{enumerate}[label=(\alph*)]
  \item $G_q$ is torsion-free, and the centralizer in $G_q$ of any non-identity element of a factor ($\langle [s]\rangle$ or $\Z^{B_q}$) is that factor itself; in particular, an element of $G_q$ with zero image in $G_q^{\mathrm{ab}}$ that commutes with $\pi_q([a])$ for some $a\in\Ai$ must be~$1$.
  \item Every non-identity element $g\in G_q$ with zero image in $G_q^{\mathrm{ab}}$ (for instance, the image of any balanced word or commutator with $\pi_q(W)\ne 1$) cannot lie in $\Z^{B_q}$, and therefore retains at least one nontrivial active syllable in $F(S_q)$ in its reduced free-product normal form.
  \item For any two distinct labels $c,d\in\Ai$ and any prime $q\mid cd$, the subgroup $\langle\pi_q([c]),\pi_q([d])\rangle\le G_q$ is free of rank~$2$ (either inside $F(S_q)$ if $q$ divides both, or as $\langle [c]\rangle*\langle [d]\rangle$ if $q$ divides one), so any freely reduced word on $\{c,d\}$ that actually contains an active letter in $\{c,d\}\cap S_q$ retains an active syllable in $G_q$ and cannot commute with $\pi_q([b])$ for any third label $b\notin\{c,d\}$.
\end{enumerate}

\begin{lemma}[Cyclic centralizers of balanced elements]\label{lem:cyclic-centralizer}
In $G_q=F(S_q)*\Z^{B_q}$, every element $g\ne 1$ with zero image in $G_q^{\mathrm{ab}}$ has infinite cyclic centralizer $C_{G_q}(g)\cong\Z$.
\end{lemma}

\begin{proof}
Write $G_q={*}_i H_i$ with $H_i$ the factors $\langle [s]\rangle$ ($s\in S_q$) and $\Z^{B_q}$. Since each $H_i$ embeds into $G_q^{\mathrm{ab}}=\bigoplus_i H_i$ and $g\mapsto 0$ in $G_q^{\mathrm{ab}}$, $g$ is not conjugate into any factor $H_i$; after conjugating in $G_q$, assume $g=h_1\cdots h_k$ is cyclically reduced of syllable length $k\ge 2$ (with $h_1$ and $h_k$ in distinct factors). Form the bipartite graph $T$ with vertex set $G_q\sqcup \bigsqcup_i (G_q/H_i)$ and an edge joining each $x\in G_q$ to $xH_i$. Uniqueness of reduced free-product normal forms shows that $T$ is a tree on which $G_q$ acts on the left with trivial edge (and $G_q$-vertex) stabilizers. Iterating $g$ spans a bi-infinite geodesic axis $L\subset T$ on which $g$ translates by step $2k>0$, and every vertex $w\in V(T)$ at distance $d$ from $L$ satisfies $\operatorname{dist}_T(w,gw)=2k+2d$, so $L=\{w\in V(T):\operatorname{dist}_T(w,gw)=2k\}$. Any $z\in C_{G_q}(g)$ preserves $\operatorname{dist}_T(-,g(-))$ and therefore preserves $L$; because $zgz^{-1}=g\ne g^{-1}$, $z$ preserves the orientation of $L$ and acts on $L$ by an even integer translation. Triviality of edge stabilizers makes the translation homomorphism $C_{G_q}(g)\to 2\Z$ injective, so $C_{G_q}(g)\cong\Z$.
\end{proof}

\subsection{Minimality and proof of Proposition~\ref{prop:minimal-word}}\label{subsec:minimality}

\begin{proof}[Proof of Proposition~\ref{prop:minimal-word}]
Among all nonempty freely reduced words $u\in F(\Ai)$ satisfying $\pi_q(u)=1$ for every prime $q$ and $|u|_a\le |w|_a$ for every $a\in\Ai$, choose $v$ of minimum reduced length (it exists by freely reducing $w$). Minimality forces $v$ to be cyclically reduced. Picking any prime $q$ dividing an occurring label (every $a\in\Ai$ is odd and at least~$3$), $\pi_q(v)=1$ implies that $v$ vanishes in $G_q^{\mathrm{ab}}=\Z^{\Ai}$, so every occurring letter has zero exponent sum and positive even multiplicity in $v$. For each occurring letter $a$, the deletion homomorphism $\del_a\colon F(\Ai)\to F(\Ai\setminus\{a\})$ descends to a homomorphism on every $G_q$ (killing $[a]$ in $F(S_q)$ if $a\in S_q$, or projecting away the $[a]$-coordinate of $\Z^{B_q}$ if $a\in B_q$). Hence $\del_a(v)$ freely reduces to a strictly shorter word satisfying all $\pi_q$ tests with no multiplicity increased; by minimality of $v$, $\del_a(v)=1$ in $F(\Ai\setminus\{a\})$ (the Brunnian property; compare Gartside and Greenwood~\cite[Sections~2--3]{GG2007} for related deletion-length questions). This proves~(i).

Let $\Ai_v=\{a\in\Ai:|v|_a>0\}$ be the occurring alphabet and $n=|\Ai_v|$. If $n\le 2$, choose $a\in\Ai_v$ and a prime $q\mid a$: then $|\Ai_v\setminus S_q|\le 1$, so $\Z^{\Ai_v\setminus S_q}$ is free on at most one generator and $\pi_q|_{F(\Ai_v)}$ is injective, contradicting $\pi_q(v)=1$. Thus $n\ge 3$.

Suppose some $a\in\Ai_v$ had $|v|_a=2$ (one $[a]$ and one $\inv{[a]}$). Cyclically rotating $v$ gives $v=[a]U\inv{[a]}V$ with $U,V$ reduced and $a$-free. Then $1=\del_a(v)=UV$ gives $V=\inv{U}$ as reduced words, so $v=[[a],U]$ with $U$ nonempty and reduced (as $[a]\inv{[a]}$ cannot occur in $v$). Choosing $q_0\mid a$ and making all letters except $a$ commute with one another maps $v$ to $1$ in $\langle [a]\rangle*\Z^{\Ai\setminus\{a\}}$, forcing the $a$-free word $U$ to have zero image in $\Z^{\Ai\setminus\{a\}}$, i.e.\ $U$ is balanced. Now for \emph{every} prime $q$, $\pi_q(v)=[\pi_q([a]),\pi_q(U)]=1$, so the balanced element $\pi_q(U)$ commutes with $\pi_q([a])$ and must equal~$1$ by observation~(a) in Section~\ref{subsec:normal-forms}. Since $U$ is strictly shorter than $v$ with $|U|_x\le |v|_x$, this contradicts minimality of $v$. Hence $|v|_a\ge 4$ for every $a\in\Ai_v$, proving~(ii).

Suppose next that $n=3$, say $\Ai_v=\{a,b,c\}$. Choose $q\mid a$ and compose $\pi_q$ with the quotient making all letters other than $a$ commute with one another to obtain $p_a\colon F(a,b,c)\to \langle [a]\rangle*\Z^{\{b,c\}}$. Viewing the cyclic word $v$ on the circle, $p_a(v)=1$ implies by iterated cancellation of opposite $[a]^{\pm 1}$ separated by zero elements of $\Z^{\{b,c\}}$ that the $|v|_a=2k\ge 4$ occurrences of $[a]^{\pm 1}$ pair via a noncrossing inverse matching on the circle whose enclosed arcs are balanced in $\{b,c\}$ (using total balance of $v$ on complementary arcs). Any noncrossing matching of $k\ge 2$ chords on $2k$ cyclic vertices contains at least two chords joining cyclically consecutive vertices (either every chord joins neighbors, giving $k\ge 2$ such chords, or any non-neighbor chord splits the circle into two nonempty arcs each containing an innermost neighbor chord). Those two neighbor chords bound two disjoint gaps $G_1,G_2$ in $v$ containing no $a$'s; each lies between opposite letters $[a]^{\pm 1}$ and $[a]^{\mp 1}$ in cyclically reduced $v$, hence is nonempty, freely reduced on $\{b,c\}$, and balanced. A nonempty balanced reduced word on $\{b,c\}$ must use both $[b]^{\pm 1}$ and $[c]^{\pm 1}$ with both signs, requiring at least two $b$-runs and two $c$-runs, hence at least four alternating runs and three internal $\{b,c\}$-transitions. Across the disjoint subwords $G_1,G_2$, the cyclic word $v$ therefore has $N_{bc}\ge 6$ cyclic adjacencies between $b$ and $c$. Repeating the argument with $p_c$ gives $N_{ab}\ge 6$ cyclic adjacencies between $a$ and $b$. Counting the two cyclic ends of each occurrence of $[b]^{\pm 1}$ in $v$ gives $2|v|_b=2N_{bb}+N_{ab}+N_{bc}\ge 6+6=12$, so $|v|_b\ge 6$, and by symmetry $|v|_a,|v|_b,|v|_c\ge 6$. This proves~(iii), giving $|v|\ge 18$ when $n=3$ and $|v|\ge 4n\ge 16$ when $n\ge 4$.

Finally, if a prime $q$ divides all but at most one label with $|w|_x\ge 4$, then since every $x\in\Ai_v$ satisfies $|w|_x\ge |v|_x\ge 4$ and $|\Ai_v|\ge 3$, at least two labels of $\Ai_v$ lie in $S_q$ and $|\Ai_v\setminus S_q|\le 1$, making $\pi_q|_{F(\Ai_v)}$ injective and ruling out $v\ne 1$.
\end{proof}

\subsection{The four gaps around a four-occurrence label}\label{subsec:four-gaps}
To prove the necessity direction of Theorem~\ref{thm:split-criterion}, assume $w\ne 1$ is an order of $(m(x))_{x\in\Ai}$ (where at most two labels have $m(x)>4$) with $\pi_q(w)=1$ for all primes $q$, and choose a minimal nonempty cyclically reduced word $v$ as in Proposition~\ref{prop:minimal-word}. Let $\Ai_v$ be its occurring alphabet and $n=|\Ai_v|$. Since $|v|_x\le m(x)$, at most two labels in $\Ai_v$ have $|v|_x>4$; Proposition~\ref{prop:minimal-word}(iii) therefore excludes $n=3$, so $n\ge 4$. Call $x\in\Ai_v$ \emph{short} if $|v|_x=4$ and \emph{long} if $|v|_x\ge 6$ (there are at most two long labels and at least $n-2\ge 2$ short labels).

If $n=4$ with two short labels $\{a_1,a_2\}$ and two long labels $\{c_1,c_2\}$ satisfying $\gcd(a_1 a_2,c_1 c_2)=1$, then~\eqref{eq:split} holds immediately; otherwise, in that two-short, two-long case, choose our base short label $a\in\{a_1,a_2\}$ so that $a$ shares a prime divisor with one of the two long labels (in all other configurations, choose any short label $a\in\Ai_v$). Write $[a]$ simply as $a$ in free-group words for legibility.

For every $x\in\Ai_v\setminus\{a\}$, $\del_x(v)=1$ in $F(\Ai_v\setminus\{x\})=\langle a\rangle * F(\Ai_v\setminus\{a,x\})$, so the four occurrences of $a^{\pm 1}$ cancel via one of at most two noncrossing inverse matchings on the circle. Partition $\Ai_v\setminus\{a\}=X\sqcup Y$ by assigning each $x$ to a matching realized by $\del_x$, rotating $v$ (and replacing $a$ by $\inv{a}$ if needed) so that $|X|\ge |Y|$ (whence $|X|\ge\lceil(n-1)/2\rceil\ge 2$) and
\begin{equation}\label{eq:four-gap-form}
  v = a U \inv{a} P a^\delta V a^{-\delta} Q,
  \qquad \delta\in\{+1,-1\},
\end{equation}
where $U,P,V,Q$ are freely reduced $a$-free words, every $x\in X$ satisfies $\del_x(U)=\del_x(V)=1$, and (when $Y\ne\varnothing$, which requires alternating signs $\delta=+1$) every $y\in Y$ satisfies $\del_y(P)=\del_y(Q)=1$ (Figure~\ref{fig:matchings}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.45cm,y=1cm]
 \foreach \i in {1,2,3,4}{
   \node[draw,circle,inner sep=2pt,font=\small] (v\i) at (\i,0) {\i};
 }
 \draw[thick] (v1.north) to[out=60,in=120] node[above] {$U$} (v2.north);
 \draw[thick] (v3.north) to[out=60,in=120] node[above] {$V$} (v4.north);
 \draw[thick,dashed] (v2.south) to[out=-45,in=-135] node[below] {$P$} (v3.south);
 \draw[thick,dashed] (v1.south) to[out=-65,in=-115] node[below] {$Q$} (v4.south);
 \node[anchor=west,font=\small] at (4.35,.32) {$X$ matching};
 \node[anchor=west,font=\small] at (4.35,-.42) {$Y$ matching};
\end{tikzpicture}
\caption{The four occurrences of $a^{\pm 1}$ in~\eqref{eq:four-gap-form} and the two noncrossing matchings $X$ (solid, enclosing $U$ and $V$) and $Y$ (dashed, enclosing $P$ and $Q$, with $Q$ running from $4$ back to $1$).}\label{fig:matchings}
\end{figure}

Because $U$ and $V$ lie between opposite letters $a^{\pm 1}$ and $a^{\mp 1}$ in cyclically reduced $v$, both are nonempty, so every $x\in X$ occurs in $U$ and in $V$. Moreover, since $|X|\ge 2$, for any label $z\in\Ai_v$ we can choose $x\in X\setminus\{z\}$; $\del_x(U)=1$ preserves the $z$-exponent sum of $U$, so $U$ and $V$ are balanced. Thus every $x\in X$ occurs with both signs ($\ge 2$ times) in $U$ and in $V$; in particular, every \emph{short} $x\in X$ satisfies $|U|_x=|V|_x=2$ and $|P|_x=|Q|_x=0$. When $Y\ne\varnothing$ ($\delta=+1$), $P$ and $Q$ are likewise nonempty and contain every $y\in Y$, and when $|Y|\ge 2$ they are balanced and every short $y\in Y$ has $|P|_y=|Q|_y=2$ and $|U|_y=|V|_y=0$.

\begin{lemma}[Balanced gaps with a twice-occurring label]\label{lem:core-commutator}
Let $W$ be a nonempty balanced freely reduced word killed by $\del_b$, where $|W|_b=2$. Then $W$ is conjugate in the free group to $[b^{\pm 1},T]$ for a nonempty freely reduced $b$-free word $T$. Every other deletion $\del_c$ ($c\ne b$) killing $W$ satisfies $\del_c(T)=1$ (so $c$ occurs in $T$); if also $|W|_c=2$, then $|T|_c=1$, and no third deletion $\del_d$ ($d\notin\{b,c\}$) can kill $W$. In particular, any matching class ($X$ or $Y$) of size at least three contains at most one short label.
\end{lemma}

\begin{proof}
Write $W=H W_0 \inv{H}$ with $W_0$ cyclically reduced. Since $W\ne 1$ and $\del_b(W)=1$, we have $W_0\ne 1$ and $\del_b(W_0)=1$, so $b$ must occur in $W_0$; if $b$ occurred in $H$, then $H$ and $\inv{H}$ would exhaust $|W|_b=2$, impossible. Thus both occurrences ($b$ and $\inv{b}$, by balance) lie in $W_0$. Rotating $W_0$ to start at $b^{\eps}$ ($\eps\in\{\pm 1\}$) gives $b^{\eps}T b^{-\eps}S$ with $T,S$ reduced and $b$-free; $\del_b(W_0)=TS=1$ gives $S=\inv{T}$, and $T\ne 1$ by cyclic reduction of $W_0$, so $W$ is conjugate to $[b^{\eps},T]$. If $\del_c(W)=1$ ($c\ne b$), then $[b^{\eps},\del_c(T)]=1$ in the free group, forcing the $b$-free word $\del_c(T)$ to equal~$1$. If $|W|_c=2$, the same argument puts both occurrences of $c^{\pm 1}$ inside $W_0$, so $2=|W_0|_c=2|T|_c$ gives $|T|_c=1$; any third deletion $\del_d$ ($d\notin\{b,c\}$) killing $W$ would give $\del_d(T)=1$, impossible since $c$ has exponent sum $\pm 1\ne 0$ in $T$.
\end{proof}

\begin{lemma}[Conjugate gap structure and rotated commutator]\label{lem:rotated-commutator}
Suppose $X$ contains a short label $b$.
\begin{enumerate}[label=(\roman*)]
  \item For either sign $\delta\in\{\pm 1\}$, $Q=\inv{P}$ as reduced words.
  \item If $Y\ne\varnothing$ (so $\delta=+1$), then $V=\inv{P}\inv{U}P$ in $F(\Ai_v)$ and rotating $v$ past its initial $a$ gives
  \begin{equation}\label{eq:rotated-comm}
    \inv{a} v a = [U, D],
    \qquad D := [\inv{a}, P] = \inv{a} P a \inv{P}.
  \end{equation}
  For every prime $q$, it is impossible that both $\pi_q(U)\ne 1$ and $\pi_q(D)\ne 1$.
  \item If $|Y|\ge 2$, then $Y$ cannot also contain a short label; consequently, when $|Y|\ge 2$ both classes have size two, with $X$ short and $Y$ long.
\end{enumerate}
\end{lemma}

\begin{proof}
Because $b\in X$ is short, $P$ and $Q$ are $b$-free while $\del_b(U)=\del_b(V)=1$. Applying $\del_b$ to~\eqref{eq:four-gap-form} gives $1=a\inv{a}P a^\delta a^{-\delta}Q=PQ$ in the free group, and since $P,Q$ are freely reduced subwords of $v$ we have $Q=\inv{P}$, proving~(i).

When $Y\ne\varnothing$ ($\delta=+1$), $1=\del_a(v)=UPVQ=UPV\inv{P}$ gives $V=\inv{P}\inv{U}P$ in $F(\Ai_v)$. Substituting $V=\inv{P}\inv{U}P$ and $Q=\inv{P}$ into~\eqref{eq:four-gap-form} and conjugating by $\inv{a}$ gives $\inv{a}va = U(\inv{a}P a\inv{P})\inv{U}(P\inv{a}\inv{P}a)=[U,D]$, which is~\eqref{eq:rotated-comm}. If for some prime $q$ both $\pi_q(U)\ne 1$ and $\pi_q(D)\ne 1$, then $1=\pi_q(\inv{a}va)=[\pi_q(U),\pi_q(D)]$ places $\pi_q(D)$ inside the centralizer $C_{G_q}(\pi_q(U))$, which is infinite cyclic by Lemma~\ref{lem:cyclic-centralizer} (as $U$ is balanced). Hence $\pi_q(U)^r=\pi_q(D)^s\ne 1$ for some nonzero integers $r,s$. Applying $\del_a$ on $G_q$ kills $\pi_q(D)=[\pi_q(\inv{a}),\pi_q(P)]$ while fixing the $a$-free element $\pi_q(U)$ inside the subgroup $F(S_q\setminus\{a\})*\Z^{B_q\setminus\{a\}}\hookrightarrow G_q$, yielding $\pi_q(U)^r=1$ in torsion-free $G_q$, a contradiction. This proves~(ii).

For~(iii), suppose $|Y|\ge 2$ and $Y$ also contained a short label $e$. Then $|P|_e=|Q|_e=2$ and $|U|_e=|V|_e=0$, while $|U|_b=2$ and $|P|_b=0$. In the free reduction of $\inv{P}\inv{U}P$, no occurrence of $e^{\pm 1}$ in $\inv{P}$ or $P$ can cancel with any letter of the $e$-free word $\inv{U}$, nor can cancellation bridge across $\inv{U}$ because $\inv{U}$ contains $b^{\pm 1}$ whereas $P$ is $b$-free. Thus the reduced form $V$ of $\inv{P}\inv{U}P$ would contain $2+2=4$ occurrences of $e^{\pm 1}$, contradicting $|V|_e=0$. Since $|X|\ge |Y|\ge 2$, Lemma~\ref{lem:core-commutator} and the bound of at most two long labels in total force one class to consist of two long labels and the other of two short labels.
\end{proof}

\subsection{Extracting a coprime four-label split: proof of Theorem~\ref{thm:split-criterion}}\label{subsec:extract-split}

\begin{proof}[Proof of Theorem~\ref{thm:split-criterion}]
For sufficiency, given distinct $a,b,c,d\in\Ai$ satisfying~\eqref{eq:split}, the freely reduced word $w_0=[[a,b],[c,d]]$ of length~$16$ uses each of $a,b,c,d$ four times (two positive, two negative); for every prime $q$, $\gcd(ab,cd)=1$ implies that either $\{a,b\}\subseteq B_q$ or $\{c,d\}\subseteq B_q$, killing one inner commutator in $G_q$ so $\pi_q(w_0)=1$. Appending adjacent pairs $x\inv{x}$ to exhaust the remaining even counts $m(x)-|w_0|_x$ yields an order of $(m(x))$ with $\pi_q(w)=1$ for all $q$ and free reduction $w_0\ne 1$.

For necessity, keep the minimal word $v$ in~\eqref{eq:four-gap-form} with $n\ge 4$, $a$ short, and $|X|\ge |Y|$. Observe first that $\pi_q(v)$ cannot vanish if every nonempty gap among $U,P,V,Q$ retains an active syllable in $G_q$ (with any empty gap occurring only between equal-sign $a$'s when $\delta=-1$, giving $a^{\pm 2}$): if $a\in S_q$, the $a$-free active syllables in $F(S_q\setminus\{a\})$ cannot cancel across $a^{\pm 1}$ or $a^{\pm 2}$; if $a\in B_q$, the $a$-free boundary passive syllables of adjacent gaps multiply with $a^{\pm 1}$ or $a^{\pm 2}$ to have nonzero $a$-coordinate in $\Z^{B_q}$, blocking any cancellation between active syllables around the circle.

A class of size at least three contains at most one short label by Lemma~\ref{lem:core-commutator}. Hence neither class has more than three members. If $|Y|\ge2$, at least one class contains a short label, since there are at most two long ones altogether. Apply the no-simultaneous-short-label argument of Lemma~\ref{lem:rotated-commutator}(iii) to that class, interchanging the matchings by a rotation if needed. The contradiction by counting letters uses only that each class has size at least two. The other class must therefore contain exactly two long labels. The first consists of only short labels, so it too has size two. We obtain the following four cases.

\emph{Case 1: $|X|=2$ and $|Y|=2$.} By Lemma~\ref{lem:rotated-commutator}(iii), rotating by one occurrence of $a$ if needed, $X=\{b,c\}$ is short and $Y=\{d,e\}$ is long. By Lemma~\ref{lem:core-commutator}, $U$ is conjugate to $[b^{\pm 1},T]$ with $|T|_c=1$, so $\del_{d,e}(U)$ is conjugate to $[b^{\pm 1},c^{\pm 1}]$; hence every prime $q\mid bc$ gives $\pi_q(U)\ne 1$. Since $b,c$ are short, $P$ is a nonempty reduced word on $\{d,e\}$ killed by $\del_d$ and $\del_e$, hence containing both $d$ and $e$; by observation~(c) in Section~\ref{subsec:normal-forms}, every prime $q\mid de$ leaves an active syllable in $\pi_q(P)$ that cannot commute with $\pi_q(\inv{a})$, giving $\pi_q(D)\ne 1$. Lemma~\ref{lem:rotated-commutator}(ii) yields $\gcd(bc,de)=1$.

\emph{Case 2: $|X|=2$, $|Y|=1$, and $X$ contains a short label $b$.} Write $X=\{b,c\}$ and $Y=\{d\}$. Since $b$ is short, $P$ is a nonempty reduced word on $\{c,d\}$ killed by $\del_d$ (so $d$ occurs in $P$), while $U$ is conjugate to $[b^{\pm 1},T]$ with $T$ a reduced word on $\{c,d\}$ containing $c$. Every prime $q\mid c$ leaves an active syllable in $\pi_q(T)$, so $\pi_q(U)\ne 1$, whence $\pi_q(D)=1$ by Lemma~\ref{lem:rotated-commutator}(ii). If $c$ occurred in $P$, then $q\mid c$ would also give $\pi_q(D)\ne 1$; thus $P=d^k$ ($k\ne 0$). Now $D=[\inv{a},d^k]$ satisfies $\pi_q(D)\ne 1$ for every prime $q\mid ad$, forcing $\pi_q(U)=1$ for every $q\mid d$; hence $d$ cannot occur in $T$, so $T=c^l$ ($l\ne 0$), every prime $q\mid bc$ detects $U$, and $\gcd(bc,ad)=1$.

\emph{Case 3: $|X|=3$.} By Lemma~\ref{lem:core-commutator}, $X=\{b,c,d\}$ with $b$ short and $c,d$ long, so $|Y|\in\{0,1\}$ by Lemma~\ref{lem:rotated-commutator}(iii). In both $U$ and $V$, $b$ occurs twice and $\del_b,\del_c,\del_d$ kill the gap, so $U$ and $V$ are conjugate to $[b^{\pm 1},T_U]$ and $[b^{\pm 1},T_V]$ with $T_U,T_V$ containing $c$ and $d$. Even if $Y=\{e\}$, neither core word $T_U,T_V$ contains $e$. Indeed deletion of $c$ kills each core word, so any $e$ in it occurs at least twice. Its commutator then uses at least four $e$'s, while the short label $e$ must also occur in $P,Q$. Thus both core words are on $\{c,d\}$; hence every prime $q\mid cd$ gives $\pi_q(U)\ne 1$ and $\pi_q(V)\ne 1$ (retaining active syllables by observation~(b) of Section~\ref{subsec:normal-forms}). If $Y=\varnothing$: by Lemma~\ref{lem:rotated-commutator}(i), $Q=\inv{P}$ is a reduced word on $\{c,d\}$; if $P\ne 1$, picking $q$ dividing a label of $P$ leaves active syllables in all four gaps $U,P,V,Q$, impossible; if $P=Q=1$, cyclic reduction forces $\delta=-1$ ($v=aU a^{-2}Va$), and any $q\mid c$ leaves active syllables in $U$ and $V$ separated by $a^{\pm 2}$, impossible. Therefore $Y=\{e\}$ with $e$ short ($\delta=+1$). Since $e\in Y$ occurs in $P$ and $Q=\inv{P}$ while $U,V$ are balanced (even $e$-counts) and $|v|_e=4$, at least one of $U,V$ omits $e$; rotating $v$ by two occurrences of $a$ if needed, $|U|_e=0$. Then every $q\mid cd$ detects $U$. In $V=\inv{P}\inv{U}P$, $P$ is $b$-free while $\inv{U}$ contains $b$ and is $e$-free, so no $e^{\pm 1}$ of $\inv{P}$ or $P$ cancels, giving $|V|_e=2|P|_e$ and $4=|v|_e=0+|P|_e+2|P|_e+|P|_e=4|P|_e$, i.e.\ $|P|_e=1$. Thus $\del_{c,d}(D)=[\inv{a},e^{\pm 1}]$ is detected by every prime $q\mid ae$, giving $\gcd(ae,cd)=1$.

\emph{Case 4: $|X|=2$, $|Y|=1$, and $X$ contains no short label.} Here $X=\{c,d\}$ is long and $Y=\{b\}$ is short, so $n=4$ with two short labels $\{a,b\}$ and two long labels $\{c,d\}$. By our initial choice of $a$, if $\gcd(ab,cd)\ne 1$ then $a$ shares a prime $q$ with $c$ or $d$, say $q\mid a$ and $q\mid c$. Because $b\in Y$ occurs in $P$ and $Q$ while balanced $U,V$ have even $b$-counts and $|v|_b=4$, rotating by two occurrences of $a$ lets us take $|U|_b=0$, so $U$ is a nonempty balanced reduced word on $\{c,d\}$ containing both $c$ and $d$, giving $\pi_q(U)\ne 1$. Since $a\in S_q$, we have $G_q=\langle [a]\rangle * G_q'$ with $G_q'=F(S_q\setminus\{a\})*\Z^{B_q}$ containing $\pi_q(U),\pi_q(P),\pi_q(V),\pi_q(Q)$; in $\langle [a]\rangle*G_q'$, $\pi_q(v)=1$ with $\pi_q(U)\ne 1$ forces the $Y$-matching $\pi_q(P)=\pi_q(Q)=1$. Hence $P$ and $Q$ are balanced, giving $|P|_b\ge 2$ and $|Q|_b\ge 2$, which exhausts $|v|_b=4$ and forces $|P|_b=|Q|_b=2$ and $|U|_b=|V|_b=0$. By Lemma~\ref{lem:core-commutator}, $P$ and $Q$ are conjugate to $[b^{\pm 1},T_P]$ and $[b^{\pm 1},T_Q]$ with $T_P,T_Q$ nonempty reduced words on $\{c,d\}$; vanishing under $\pi_q$ (where $c\in S_q$) forces $T_P$ and $T_Q$ to omit $c$, so $T_P=d^{k_1}$ and $T_Q=d^{k_2}$ ($k_1,k_2\ne 0$). Choosing any prime $q'\mid d$ now makes $U,P,V,Q$ balanced words with non-identity images in $G_{q'}$, so all four gaps retain active syllables, a contradiction. This completes the proof of Theorem~\ref{thm:split-criterion}.
\end{proof}

\begin{remark}[General alphabets where every prime leaves two passive labels]\label{rem:joint-kernel-general}
Suppose $\Ai$ is nonempty and every prime dividing a label leaves at least two passive labels. Without multiplicity bounds $\bigcap_q\ker\pi_q$ is then nontrivial. Indeed the free group has rank at least three. For each of the finitely many relevant primes the normal kernel contains a nontrivial passive commutator. Intersect two such nontrivial normal subgroups by taking a commutator of one nonidentity element from each, after conjugating the second as necessary. This can be done with noncommuting elements. In the free Cayley tree each nonidentity element translates along a unique axis, commuting elements preserve that axis, and some group translate of any axis differs from a prescribed one. Otherwise the entire free group would preserve a line and act on it freely by translations, contradicting nonabelianity. Induction now gives a nontrivial element of the finite intersection. It is balanced and hence also passes all primes not dividing a label.
\end{remark}

\section{Verification and reproducibility}\label{sec:checks}

All results in this article rest on the written mathematical proofs in Sections~\ref{sec:average}--\ref{sec:words-proofs} and Appendix~\ref{sec:exception}. Specifically:
\begin{enumerate}[label=(\arabic*)]
  \item Proposition~\ref{prop:minimal-word}, Theorem~\ref{thm:split-criterion}, and Example~\ref{ex:discrete-scopes} are proved unconditionally from standard free-product normal forms~\cite[Chapter~IV, Section~1]{LS2001} with zero external topological inputs.
  \item Theorem~\ref{thm:prime-obstruction}, the balanced equivalences of Corollary~\ref{cor:slice-ribbon}, and Corollary~\ref{cor:independent-mutants} use in particular the published Casson--Gordon Witt-class vanishing theorem for topologically slice and $(1.5)$-solvable knots~\cite[Theorem~2]{CG1986},~\cite[Theorem~9.11]{COT2003},~\cite[Theorem~B.1]{CHH2013},~\cite[Theorems~5.1--5.2]{Manchester2025}, Toffoli's published formulas for the Atiyah--Patodi--Singer $\rho$-invariant~\cite[Theorem~2.6, Proposition~2.7, Corollary~2.11, and Theorem~3.9]{Toffoli2022}, and (for constructing ribbon disks when $w=1$) Lecuona's ribbon band move~\cite[Proposition~2.1]{Lecuona2015}.
  \item The unbalanced smooth slice implication in Corollary~\ref{cor:slice-ribbon} uses in addition Lecuona's smooth multiset theorem~\cite[Theorem~1.1(2)]{Lecuona2015}, Kim, Lee, and Song's Fox--Milnor exclusion for $a\equiv 3\pmod 4$~\cite[Theorem~4.2]{KLS2022}, and Saurabh's Fox--Milnor exclusion for $a\equiv 1\pmod 4$~\cite[Sections~2--5]{Saurabh2026}, whose complete algebraic proof is verified directly in Appendix~\ref{sec:exception}.
\end{enumerate}

\subsection*{Scope of formalization}
No Lean proof of this paper is supplied. CraneBW~\cite[Section~9]{CraneBW2026} reports 59 Lean~4.36.0 declarations checking algebra in its seven-strand argument, including a factorization used in the box transfer. A separate library, \emph{Quantum topology in Lean}, has a conditional theorem on three odd twists~\cite{QT}. Neither supplies our word criterion, two-filling formula or four-dimensional inputs. Potential algebraic targets include Section~\ref{sec:words-proofs}, the identity~\eqref{eq:Ji-inv}, the matrix congruence in the proof of Proposition~\ref{prop:rho-jump}, and the polynomial manipulation in Appendix~\ref{sec:exception}. The full statements of Propositions~\ref{prop:rho-jump} and~\ref{prop:exceptional-exclusion} also involve topology.

\subsection*{Supporting offline falsification checks}
The private checks used Python~3.12.3, SymPy~1.12 and C++17. The counts below refer to five earlier programs. A later symbolic script stopped at an unevaluated trigonometric simplification. A corrected check rewrote the expressions in exponentials and compared cleared polynomial coefficients. The original five programs were replayed separately.
\begin{itemize}
  \item \emph{Finite-field box and drilled-collar checks:} Over $\F_{2521}$ (with a primitive element $g$, $u=g,g^{11},g^{-1}$ and $z=g^{2520/q}$), crossing-by-crossing Fox differentiation of~\eqref{eq:braid-step} matched~\eqref{eq:Ji-inv} and~\eqref{eq:Ti} across $4{,}596$ single-box specializations ($q\in\{3,5,7\}$, $a\in\{3,5,7,9,15,21,27,45,105\}$, both twist and bridge signs), $540$ ribbon graphs with two odd boxes and one even box, $2{,}988$ nested or adjacent graphs with four odd boxes (all yielding $D_d=0$), $1{,}494$ crossed graphs with four odd boxes ($D_d\ne 0$ tested in the $1{,}008$ cases in which both pairs jump), and $72$ nonclosed cases with $q\mid c$ checking $U^c=I_2$. The accompanying strict sign check used rational arithmetic. Field arithmetic alone gives no ordering.
  \item \emph{Symbolic Maslov and polynomial checks:} Exact SymPy arithmetic verified the Maslov block congruence $\psi\sim \eps c^2(D_d+c^{-1}I_2)$ for both $\eps\in\{\pm 1\}$ and checked the degree, parity, endpoints and content bounds for $Q$ and sampled the substitutions at rational points. The corrected supplementary check also verified the polynomial identities~\eqref{eq:cayley-pullback} and~\eqref{eq:Q-def} after clearing denominators in Appendix~\ref{sec:exception} for $m\in\{3,5,7,11,19,49\}$ (degrees $10$ through $194$).
  \item \emph{Pretzel permutation and chord-basis checks:} Direct normal-form evaluation of $\pi_3(w)$ matched independent chord-midpoint tests over all $24$, $10{,}080$, and $40{,}320$ distinct permutations of $(3,9,-3,-9)$, $(3,-3,3,-3,9,-9,5,-5)$, and $(3,-3,9,-9,5,-5,7,-7)$, and confirmed exact equivalence $\bigcap_q\ker\pi_q=\{w=1\}$ across all $720$ permutations of $(3,-3,5,-5,m,-m)$ ($240$ freely trivial lists, $120$ reversal classes) for $m\in\{7,9,15,225\}$.
  \item \emph{Coprime-split family and gap-deletion checks:} Exhaustive Python assertions tested all $\binom{16}{4}=1{,}820$ four-element subsets of $\{3,\allowbreak 5,\allowbreak 7,\allowbreak 9,\allowbreak 11,\allowbreak 15,\allowbreak 21,\allowbreak 25,\allowbreak 27,\allowbreak 33,\allowbreak 35,\allowbreak 39,\allowbreak 45,\allowbreak 55,\allowbreak 65,\allowbreak 77\}$ ($404$ admitting a coprime split), $2{,}880$ active-set evaluations on asymmetric four-generator templates ($160$ separated yet detected, illustrating the distinction in Example~\ref{ex:discrete-scopes}(c)), the $\Ai_k$ families of Example~\ref{ex:discrete-scopes}(b) for $2\le k\le 7$, the length-$34$ counterexample of Example~\ref{ex:discrete-scopes}(d), and $1{,}024$ short-arm pairs plus conjugate and three-deletion controls in Section~\ref{subsec:extract-split}.
  \item \emph{Exhaustive half-word joint-kernel enumeration:} A C++17 meet-in-the-middle search compared the exact reduced images for each singleton active set. Writing the word as $uv^{-1}$ with equal length halves, signed permutations fixed the first letter of $u$ and made the first letter of $v$ either its inverse or a second positive generator. Requiring distinct last letters avoids cancellation at the join. This enumerated $4{,}347{,}243$ normalized reduced half-words for three letters through total word length $18$ and four letters through length $16$, finding zero nonempty cyclically reduced joint-kernel collisions on three letters through length $18$ and $32$ normalized full-alphabet collisions on four letters at length $16$ (each having multiplicity~$4$ per letter and passing on two complementary active pairs).
\end{itemize}
These are counts of tests, including repeated parameter choices, not knot counts. No computation enters the proofs. The scripts and outputs remain in a private research archive. No public data or formalization link is asserted.

\appendix
\section{Fox--Milnor exclusion of the exceptional multiset}\label{sec:exception}

For the smooth balance step in Corollary~\ref{cor:slice-ribbon}, we record the Fox--Milnor exclusion of Lecuona's exceptional multisets~\cite[p.~2136]{Lecuona2015}. The theorem below is due to Kim, Lee, and Song~\cite[Theorem~4.2]{KLS2022} for $a\equiv 3\pmod 4$ and to Saurabh~\cite[Proposition~2.2, Theorem~2.5, and Sections~3--5]{Saurabh2026} for $a\equiv 1\pmod 4$.

\begin{proposition}[Kim--Lee--Song~\cite{KLS2022}; Saurabh~\cite{Saurabh2026}]\label{prop:exceptional-exclusion}
Let $a\ge 3$ be an odd integer, let $h\ge 0$, and let $b_1,\dots,b_h\ge 3$ be odd integers. For every permutation $(p_0,\dots,p_{2h+2})$ of
\begin{equation}\label{eq:exceptional-multiset}
  a,\quad -a-2,\quad -\frac{(a+1)^2}{2},\quad b_1,\, -b_1,\dots, b_h,\, -b_h
\end{equation}
and for its mirror $(-p_0,\dots,-p_{2h+2})$, the Alexander polynomial of $K=P(p_0,\dots,p_{2h+2})$ fails the Fox--Milnor condition $\Delta_K(t)\doteq f(t)f(t^{-1})$ in $\Z[t,t^{-1}]$; in particular, $K$ is not algebraically, topologically, or smoothly slice.
\end{proposition}

\begin{proof}
Because $\Delta_{\overline{K}}(t)\doteq \Delta_K(t^{-1})\doteq \Delta_K(t)$, it suffices to treat permutations $K$ of~\eqref{eq:exceptional-multiset}. Transposing two adjacent pretzel boxes is achieved by an orientation-preserving $180^\circ$ Conway mutation on a three-ball enclosing the two boxes, which preserves the Alexander polynomial up to units $\pm t^r$~\cite[Section~3]{KL1999}. Hence $\Delta_K(t)\doteq \Delta_{K_0}(t)$ where $K_0=P(b_1,-b_1,\dots,b_h,-b_h,a,-a-2,-(a+1)^2/2)$. Applying Lecuona's ribbon band move~\cite[Proposition~2.1]{Lecuona2015} $h$ times to the adjacent pairs $(b_j,-b_j)$ and capping the $h$ split unknots produces a smooth ribbon concordance between the three-strand core knot $P_a:=P(a,-a-2,-(a+1)^2/2)$ and $K_0$, so $K_0\#(-P_a)$ is smoothly slice. By the Fox--Milnor theorem~\cite[Theorem~2, p.~262]{FM1966} (see also~\cite{Levine1969}), $\Delta_{K_0}(t)\Delta_{P_a}(t^{-1})$ is a norm $g(t)g(t^{-1})$ up to units; in the unique factorization domain $\Z[t,t^{-1}]$, where self-reciprocal irreducibles occur with even multiplicity in any norm, $\Delta_K(t)$ admits a Fox--Milnor factorization if and only if $\Delta_{P_a}(t)$ does~\cite[Proposition~2.2]{Saurabh2026}.

For $a\equiv 3\pmod 4$, $\Delta_{P_a}(t)$ admits no Fox--Milnor factorization by~\cite[Theorem~4.2]{KLS2022}.

Assume henceforth that $a\equiv 1\pmod 4$, and follow~\cite[Sections~3--5]{Saurabh2026}. Write $a=2m-1$ and $b=a+2=2m+1$, so $m=(a+1)/2\ge 3$ is \emph{odd}, $k:=m-1\ge 2$ is \emph{even}, and $D:=ab=4m^2-1$. By Lecuona~\cite[Section~4.2 and Appendix, pp.~2151--2152 and~2172]{Lecuona2015}, $\Delta_{P_a}(t)$ is represented by
\begin{equation}\label{eq:lecuona-delta}
  \Delta_a(t) = \frac{(1+t^a)(1+t^b)}{(1+t)^2} - m^2 t^{a-1}(t-1)^2 \in \Z[t],
\end{equation}
which is monic and reciprocal of degree $2a$ with $\Delta_a(0)=\Delta_a(1)=1$. Suppose for contradiction that $\Delta_a(t)\doteq f(t)f(t^{-1})$. Shifting $f$ to have nonzero constant term, comparing extreme terms and signs at $t=1$, and replacing $f$ by $-f$ if needed normalizes the factorization to $\Delta_a(t)=f(t)t^a f(t^{-1})$ with $f\in\Z[t]$ monic of degree~$a$.

Set $t=(1+u)/(1-u)$, $G(u)=(1-u)^a f\big(\frac{1+u}{1-u}\big)\in\Z[u]$ (of degree at most~$a$), and $E(u)=\frac{1}{2}\big((1+u)^{2m}+(1-u)^{2m}\big)$. Expanding $(1-u)^{2a}\Delta_a\big(\frac{1+u}{1-u}\big)$ gives
\begin{equation}\label{eq:cayley-pullback}
  G(u)G(-u) = E(u)^2 - u^2(1-u^2)^{2k}(u^2+D).
\end{equation}
Parametrize $v^2-u^2=D$ by $u=(s-D/s)/2$ and $v=(s+D/s)/2$, so that~\eqref{eq:cayley-pullback} becomes $G(u(s))G(-u(s))=L(s)L(-D/s)$ for $L(s):=E(u)+uv(1-u^2)^k\in\Q[s,s^{-1}]$. The Laurent polynomials $L(s)$ and $L(-D/s)$ are coprime in $\Q[s,s^{-1}]$: a common complex root would satisfy $E(u)=0$ and $uv(1-u^2)^k=0$, whereas $E(0)=1$, $E(\pm 1)=2^a\ne 0$, and at $v=0$ ($u^2=-D$) we have $E(u)=\sum_{j=0}^m \binom{2m}{2j}(-D)^j\equiv 1\pmod D$ with $D>1$.

To clear denominators, put $X=(s-a)(s+b)=s^2+2s-D$, $Y=(s-b)(s+a)=s^2-2s-D$, and $B(s)=(X^m-Y^m)/(2s)=2\sum_{j=0}^k X^j Y^{k-j}\in\Z[s]$ (since $X-Y=4s$). Because $1+u=X/(2s)$, $1-u=-Y/(2s)$, $k$ is even, and $XY+s^4-D^2=2s^2(s^2-D-2)$, direct algebra yields
\begin{equation}\label{eq:Q-def}
  Q(s) := 2^a s^{a-1} L(s) = B(s)^2 + (XY)^k(s^2-D-2) \in \Z[s].
\end{equation}
Here $B(s)^2$ is even of degree $4k$ and $(XY)^k(s^2-D-2)$ is even and monic of degree $4k+2=2a$, so $Q(s)$ is even and monic of degree $2a$, with $Q(0)=(4m^2-D-2)D^{2k}=-D^{2k}\ne 0$. Let $H(s)\in\Q[s]$ be the monic greatest common divisor of $Q(s)$ and $s^a G(u(s))$. By coprimality of $L(s)$ and $L(-D/s)$ and $Q(0)\ne 0$, every irreducible factor of $Q(s)$ splits its multiplicity in $G(u(s))G(-u(s))$ between $H(s)$ and, by evenness $Q(-s)=Q(s)$, the reflected polynomial $H(-s)$. Comparing degrees and leading signs (using that $a$ is odd, so $(-s)^a=-s^a$) gives $Q(s)=-H(s)H(-s)$ with $\deg H=a$, and Gauss's lemma implies $H\in\Z[s]$.

For $d\in\{a,b\}$, one of $X(d),Y(d)$ vanishes and the other is $\pm 4d$, so $B(d)=\pm 2^a d^k$ and $Q(d)=(2^a d^k)^2$. Because $d\mid D$, both $X(dy)$ and $Y(dy)$ lie in $d\,\Z[y]$, so $d^{2k}$ divides the content of $Q(dy)=-H(dy)H(-dy)$; as $H(dy)$ and $H(-dy)$ have equal content, Gauss's lemma gives $d^k\mid H(\pm d)$. Substituting $s=a+2y$ makes $X=4y(a+1+y)$, $Y=4(y-1)(a+y)$, and $s^2-D-2=4\big(y(a+y)-m\big)$, so $2^{2a}$ divides the content of $Q(a+2y)=-F(y)F(-a-y)$ where $F(y)=H(a+2y)$; since $y\mapsto -a-y$ preserves content over $\Z[y]$, Gauss's lemma gives $2^a\mid F(y)$ coefficientwise, hence $2^a\mid H(\pm a),H(\pm b)$. Because $d\in\{a,b\}$ is odd, $2^a d^k$ divides both $H(d)$ and $H(-d)$, while $-H(d)H(-d)=Q(d)=(2^a d^k)^2$; thus $H(-d)=-H(d)$ and $|H(d)|=2^a d^k$.

Write $H(a)=\eps_a 2^a a^k$ and $H(b)=\eps_b 2^a b^k$ with $\eps_a,\eps_b\in\{\pm 1\}$. Modulo $m$, we have $b=2m+1\equiv 1\equiv -(2m-1)=-a\pmod m$, so $H(b)\equiv H(-a)=-H(a)\pmod m$. Since $k$ is even, $a^k\equiv (-1)^k=1\pmod m$ and $b^k\equiv 1\pmod m$, giving $m\mid 2^a(\eps_a+\eps_b)$. Because $m\ge 3$ is odd, $\gcd(m,2^a)=1$ and $|\eps_a+\eps_b|\le2<m$, forcing $\eps_b=-\eps_a$ and hence $H(a)H(b)<0$. By the intermediate value theorem, $H(s_0)=0$ (and thus $L(s_0)=0$) for some real $s_0\in(a,b)$. Yet on $[a,b]$, $u(s)$ increases from $-1$ to $+1$, so $|u|\le 1$, $0\le (1-u^2)^k\le 1$, $0<v=\sqrt{u^2+D}\le\sqrt{1+4m^2-1}=2m$, and $E(u)\ge 1+\binom{2m}{2}u^2=1+m(2m-1)u^2$, whence
\[
  L(s) \ge 1 + m(2m-1)u^2 - 2m|u| = (1-m|u|)^2 + m(m-1)u^2 > 0
\]
for all $s\in[a,b]$ (strictly positive both at $u=0$ and for $u\ne 0$ as $m\ge 3$), a contradiction.
\end{proof}

\bibliographystyle{amsplain}
\bibliography{references}
\end{document}